\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.13in,top=1.1in,bottom=1.13in,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,enumitem,fancyhdr,xcolor}
\definecolor{ink}{RGB}{25,65,91}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Simultaneous distance readings on random self-affine sets},
 pdfsubject={Random self-affine sets and pinned distance configurations},
 pdfkeywords={geometric measure theory, random self-affine sets, pinned stars,
 branching processes, conditional measures, dimension conservation, Hausdorff gauges},
 pdfauthor={Mark Gladden - Astra 6.3}]{hyperref}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\mathrm d}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dimH}{\dim_{\mathrm H}}

\newcommand{\e}{\mathrm e}

\newcommand{\push}{_{\#}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\Kcal}{\mathcal K}
\newcommand{\Astar}{A_*}
\newcommand{\Dstar}{D_*}
\newcommand{\gam}{\gamma_*}
\newcommand{\elln}{\ell(n)}
\newcommand{\ph}{\varphi}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Simultaneous distance readings\\[3pt] on random self-affine sets\par}
\vspace{11pt}
{\large Mark Gladden - Astra 6.3\par}
\vspace{3pt}
EQP.ai research laboratory
\end{center}
\begin{abstract}
A branching tree with independent copies of a bounded offspring list
of mean length $M>1$ codes a compact set in $\R^{p+1}$, $p\ge2$,
by ordinary place value. The normalized mean label counts factor into
uniform digits on $p-1$ slow axes of bases $A_i<B$ and a joint law
on two faster axes of bases $B<C$. Siblings may be dependent and labels
may repeat. Almost surely on survival we decide positivity of $p$-volume for the vector of
distances to $p$ centers, simultaneously for all tuples with invertible
slow difference matrix and nonzero fast part. Two entropy constraints
count distinct words and expected copies. When both bind at dimension $p$
and the optimizing row law is nonuniform, an affine relation between
log expected multiplicity and log row probability gives a cutoff at
$(\log C/\log B)^{1/3}$. Equality gives zero Hausdorff $p$-measure.
In positive critical cases, fibers over a set of positive volume are
uncountable of dimension zero for nonuniform optimizing rows and finite
for uniform rows. Above criticality, any fixed countable family
of full-support laws satisfying both constraints strictly gives
equivalent, absolutely continuous reading distributions. At almost every
reading under each such law the whole fiber attains the optimized
dimension, which can exceed the dimension of the conditional law.
We give sharp gauge transitions and the example of eight children with
independent fair bits in bases $2,3,6$.
\end{abstract}

\section{The model and the decisions}\label{sec:results}

How many points of a random compact set are compatible with several
distance measurements of the same point? There are two choices of
typicality in this question. One can look for a set of readings of positive
Lebesgue measure, or draw an input from the population that generated the
set. Even when the sampled readings have a density, a conditional sample
can see only a small part of the geometric fiber.

For example, give every vertex eight children and label every edge by an
independent triple of fair bits. Read the three digit streams in bases
$2,3,6$. Almost surely every pair of centers differing in the first
coordinate and in at least one other coordinate gives a joint distance
law with a density under uniform ray sampling. The intersection of the set
with the two spheres at almost every sampled reading has dimension
\[
             \log_3 2+\log_6 2-1=0.01778256\ldots .
\]
Seven children give zero area. Changing just the coupling of the last two
bits can separate the two notions of typicality. We return to these
examples in Section~\ref{sec:examples}.

\subsection{Labels and observations}

Fix $m\ge1$, $p=m+1$, integer bases $2\le A_i<B<C$ for $1\le i\le m$,
and write
\[
 a=\prod_i A_i,\qquad r=\frac{\log C}{\log B},\qquad
 \elln=\lceil rn\rceil .
\]
All logarithms without a base are natural. Use the full slow alphabet
$\mathcal X=\prod_i\{0,\ldots,A_i-1\}$. Let $P$ be a law with support $S\subset\{0,\ldots,B-1\}\times\{0,\ldots,C-1\}$.
Write $y$ for a represented row, $z$ for a column and $N_y$ for the
number of choices in row $y$.

Each vertex independently receives a copy of the same random list of at
most $D_0<\infty$ children with labels in $\mathcal X\times S$.
Empty lists and repetitions are
allowed. The only condition on the mean counts is
\begin{equation}\label{mean}
 \E\,\#\{\text{children labelled }(\xi,y,z)\}
       = M P(y,z)/a,\qquad \xi\in\mathcal X,\quad M>1 .
\end{equation}
Here $M$ is the mean list length. Independence and uniformity of the
slow digits, and independence from the fast pair, are conditions on the
\emph{normalized mean counting law}. Labels in one list can depend on
one another and on its length. In the special model of independent draws,
given the length the labels are independent with that mean law.

An infinite ray gives a point $(x,v)=(x_1,\ldots,x_m,y,z)$ by ordinary
place-value coding, for instance $y=\sum_{i\ge1}y_i B^{-i}$.
We use the same letters for the coordinates and their generic digits.
Let $K$ be the compact set of all coded rays. For centers
$c_0,\ldots,c_m\in\R^{m+2}$ put
\[
 F(X)=(|X-c_i|)_{i=0}^m,\qquad K_t(F)=K\cap F^{-1}(t).
\]
A tuple is \emph{admissible} if the matrix $[U\ V]$ with rows
$c_i-c_0$, $1\le i\le m$, has $\det U\ne0$ in its $m$ slow columns
and $V\ne0$ in its last two columns. This includes the condition that
every $m$-column minor be nonzero. Volume means $\LL^p$.

For each fixed list model, one event of conditional probability one
on survival works for all admissible tuples. In particular,
the tuple may be selected from knowledge of the whole tree. Exceptional
sets of readings may depend on the tuple. In assertions about almost
every reading with respect to volume we omit empty fibers. A countable
family of sampling laws, when specified, is fixed before this event.

\subsection{Two entropy constraints}

Write $H$ for Shannon entropy with $0\log 0=0$. For a probability
vector $Q$ on $S$ let $Q_y$ denote its row marginal and put
$h(Q)=H(Q)$ and $b(Q)=H(Q_y)$. Define
\begin{align}
 w(y,z)&=\log(MP(y,z)/a), & \lambda(Q)&=\E_Q w, \nonumber\\
 J(Q)&=h(Q)+(r-1)b(Q)-\log C, &
 L(Q)&=J(Q)+\lambda(Q), \label{constraints}\\
 d(Q)&=\min\{J(Q),L(Q)\}/\log C, &
 \beta&=\max_Q d(Q).\nonumber
\end{align}
The first constraint counts available words. In the second,
$h(Q)+\lambda(Q)=\log(M/a)-D(Q\Vert P)$ accounts for expected copies.
Here $D$ is relative entropy. A law is \emph{strict} if $d(Q)>0$.

We give the optimization explicitly. For $0\le t\le1$ let
\begin{align}
 S_y(t)&=\sum_{z:(y,z)\in S}P(y,z)^t,\qquad
 Z(t)=\sum_y S_y(t)^{1/r},\nonumber\\
 f(t)&=t\log(M/a)+r\log Z(t)-\log C,\label{pressure}\\
 q_y&=S_y(t)^{1/r}/Z(t),\qquad
 Q_t(y,z)=q_y P(y,z)^t/S_y(t).\nonumber
\end{align}
Maximizing first within rows and then between rows gives
$f(t)=\max_Q(J(Q)+t\lambda(Q))$ with unique maximizer $Q_t$.
Indeed the two deficits are the average conditional relative entropy
and $r$ times the row relative entropy from the displayed laws.
Thus $f$ is convex and $f'(t)=\lambda(Q_t)$ by differentiation.
At a minimum the derivative is zero in the interior, nonnegative at
$0$ or nonpositive at $1$. In each case $\min(J,L)(Q_t)=f(t)$.
Since $\min(J,L)\le J+t\lambda$ pointwise, this proves
\begin{equation}\label{duality}
             \beta\log C=\min_{0\le t\le1} f(t).
\end{equation}
The maximizing $Q$ is unique since $\min(J,L)=J+\min(0,\lambda)$
is strictly concave. It has full support. If there are two minimizing
parameters, their identical $Q_t$ and the identity
\begin{equation}\label{logQ}
 \log Q_t(y,z)=t w(y,z)-(r-1)\log q_y-\log C-f(t)
\end{equation}
give $w=0$ everywhere. In this case choose $t=1$.

\begin{theorem}[Volume and fibers]\label{thm:main}
If $\beta<0$, every Lipschitz image of $K$ in $\R^p$ has zero volume.
If $\beta\ge0$, then $\dimH K=p+\beta$ and for every Lipschitz map
into $\R^p$ the fibers have Hausdorff dimension at most $\beta$ at
volume-almost every reading. If $\beta>0$, every admissible $F$ has
positive image volume, with $\dimH K_t(F)=\beta$ on a set of positive
volume.
\end{theorem}

At $\beta=0$ take the minimizing parameter $t$ above and abbreviate
$Q=Q_t$, $q=Q_y$, $b=H(q)$ and $\lambda=\lambda(Q)$.
Put $R_0=\#\{y:N_y>0\}$ and $d_y=\log_B R_0$.

\begin{theorem}[Critical decision]\label{thm:crit}
Suppose $\beta=0$. The following rules decide positivity for every
admissible $F$.

\smallskip\noindent
\textbf{Nonuniform $q$.} There is positive volume if $\lambda\ne0$ or
if $w$ is not an affine function of $\log q_y$ on the whole of $S$.
In the remaining case write
\[
 \lambda=0,\qquad w(y,z)=k(\log q_y+b),\qquad
 \Astar=\min\{r-tk,\ r+(1-t)k\}.
\]
There is positive volume precisely when $\Astar>r^{1/3}$.
At and below the cutoff, $\HH^p(K)=0$.
In all positive cases with nonuniform $q$, one can choose a probability
on $K$ before the tuple so that each reading law has a density and
almost every reading under it has an uncountable fiber of dimension zero.

\smallskip\noindent
\textbf{Uniform $q$.} The decision is as follows.
\begin{enumerate}[label=(\roman*)]
\item If $0<t<1$, then $\HH^p(K)=0$.
\item If $t=0$, the volume is positive precisely when
$d_y\in\{0,1\}$ and $\lambda>0$.
\item If $t=1$, the volume is zero for $0<d_y<1$. For $d_y=1$ it is
positive precisely when each list almost surely contains exactly one
child for each $(\xi,y)$, ignoring $z$. For $d_y=0$ the same rule
holds for $(\xi,z)$.
\end{enumerate}
In the positive uniform cases $0<\HH^p(K)<\infty$ and for every
Lipschitz map to $\R^p$ the fibers are finite at volume-almost every
reading.
\end{theorem}

In particular independent draws give zero volume in case (iii).
The convention for $w=0$ is essential to the formulation.
In the mixed nonuniform case both $J$ and $L$ vanish. The two
coefficients of the centered row sum come from using the better of the
two word counts at every prefix. The smaller coefficient controls
positive fluctuations and the larger one controls negative fluctuations.

\subsection{Which readings are sampled?}

For a full-support law $Q$ on $S$, assign to each vertex at depth $n$
weight $M^{-n}\prod_{i=1}^n(Q/P)(y_i,z_i)$. Summing over descendants
and taking limits on fixed ray cylinders gives a measure $\Gamma_Q$,
also denoted by $\Gamma_Q$ after coding. Changing $Q$ reweights the
same tree. The ordinary population is $\Gamma_P$ normalized by its
total mass. It is the limit of uniform sampling at a distant generation.
With varying list lengths this can differ from choosing uniformly
among the children at each step. We prove existence and
nonvanishing in the cases used below. A measure is exact dimensional of
dimension $s$ if $\log\mu(B(X,\rho))/\log\rho\to s$ at $\mu$-almost
every $X$ as $\rho\downarrow0$.

\begin{theorem}[Sampling and optimization]\label{thm:sample}
Suppose $\beta>0$. Fix in advance any countable collection of full-support
strict laws. On survival all their measures are nonzero and, for every
admissible $F$, their pushforwards are mutually absolutely continuous
and absolutely continuous with respect to volume. For each such $Q$,
at $F\push\Gamma_Q$-almost every reading $u$, the whole fiber
$K_u(F)$ has Hausdorff dimension $\beta$ and the conditional spatial
law of $\Gamma_Q$ is exact dimensional of dimension $d(Q)$.
If $d(P)\le0$, the ordinary population is carried by a set of zero
$\HH^p$-measure. Its image under every Lipschitz map into $\R^p$
is singular.
\end{theorem}

Equivalence refers to the null sets of the indicated measures.
The conclusion allows regions of the image where all their densities
vanish. We make no typical whole-fiber assertion for a singular population.

\begin{cor}[Sampling at criticality]\label{cor:boundary}
Suppose $\beta=0$ and the volume decision is positive. If $q$ is
nonuniform the ordinary population is carried by an $\HH^p$-null set.
If $q$ is uniform the optimizing $\Gamma_Q$ has absolutely continuous
readings and finite fibers almost surely under those readings, for
every admissible tuple. The ordinary population then has this property
if $P=Q$ and has an $\HH^p$-null carrier otherwise.
\end{cor}

\subsection{Context and plan}

The set $F(K)$ is a pinned $p$-star distance set. For general compact
sets in $\R^{p+1}$ the threshold in Borges, Ou and Pasquariello
\cite[Definitions 1.7--1.8 and Theorem A]{BOP} specializes to
$p+(p+1)/(2p+3)$. For a Frostman exponent strictly above it they
obtain $L^2$ densities for almost every pin tuple under product
sampling from the set, with the pins and target restricted to separated
positive-mass compact pieces off the origin and the pin vectors uniformly
linearly independent. Greenleaf et al.\ \cite[Theorem 1.7]{GPPP}
give slice lower bounds for smooth configuration maps of full partial
ranks under a uniform Sobolev smoothing hypothesis. For compact input
and pin sets of positive dimensions $s_X,s_Y$ in ambient dimensions
$d_X,d_Y$, their surplus is $\kappa=s_X+s_Y-d_X-d_Y+2\alpha_\Phi$,
where $\alpha_\Phi$ is the smoothing order. For $0<\epsilon<\kappa$
they obtain slice dimension at least $\kappa-\epsilon$ on positive
volume for almost every pin under a suitable Frostman law.
Here the input has a special branching structure. The pins may lie
outside $K$ and may be chosen after sampling the tree. For example,
the eight-child source has dimension below the general $17/7$
threshold just cited. We obtain local $L^2$ estimates on restrictions
and global absolute continuity, without a global $L^2$ assertion.

For a regular $M$-ary tree with independent edge labels of law $\pi$
coding a self-similar system under the open set condition, Allaart and
Streck \cite[Theorem 2.1]{AS} already have the correction
$\min(0,\sum_i Q_i\log(M\pi_i))$ to entropy at label frequencies $Q_i$
in the dimension numerator.
The source dimension in Theorem~\ref{thm:main} is also accessible by the
coordinate projection theory of Barral and Feng
\cite[Theorems 2.7 and 2.8 and Section 2.6]{BF}. An extra, fastest digit recording the
child index turns each list into a random subset of distinct labels.
Dropping that coordinate restores $K$. Equal slow bases can be grouped
into vector alphabets. Symbolic balls at a given scale and Euclidean
grid cells then correspond up to bounded overlap, even at endpoints.
For the weights $Q/(MP)$ per child, the entropy
of the weights is $\log M-D(Q\Vert P)$. The visible entropy is
$\log a+h(Q)$, and after removing $z$ it is $\log a+b(Q)$.
When $L(Q)\ge0$, the weight entropy is at least $\log a+b(Q)$
since $r b(Q)\le\log C$. The bounded list and weights give the required
moment, and this positive entropy gives nondegeneracy. Thus only the
first visible entropy can be clipped in their projection formula.
The slow terms telescope, giving
\[
 m+\frac{\min(h(Q),\log(M/a)-D(Q\Vert P))+(r-1)b(Q)}{\log C}
 =p+d(Q).
\]
At the optimizer this gives the source lower bound when $\beta\ge0$.
We prove both bounds directly. Below threshold the abbreviated bound
need not give the dimension. The coordinate formula alone gives no
volume decision at equality.

Simultaneous projection results for fractal percolation include
intervals in every planar pinned distance set under the directional
condition of Rams and Simon \cite[Theorem 4]{RS} and absolute continuity
of all line projections in homogeneous planar percolation with grid
size $k$ and retention probability above $1/k$
\cite[Theorem 2.1]{PR}.
Falconer and Jin \cite[Theorem 3.4]{FJ} obtain sections within arbitrary
slack of the dimension surplus on positive volume for all rank-$k$
orthogonal projections of homogeneous cube percolation of dimension
above $k$. Shmerkin and Suomala \cite[Corollary 12.10(iii)]{SS}
obtain equality on open sets of readings when the projection kernel
is parallel to no coordinate hyperplane. Benjamini, Gurel-Gurevich
and Solomyak \cite[Theorem 1.1]{BGS} compare random and deterministic
Sobolev norms for a scalar branching model with independent labels.
The uniform convergence method of Shmerkin
and Suomala \cite[Theorem 4.1]{SS} combines concentration, nets and
parameter regularity. Here a long thin parent can affect many separated
cells, and several vertices can have identical spatial addresses. We
exploit independence between parents and average over the slow prefixes.
We record transverse positions in the density estimate to count spatially
distinct solutions.

Peres \cite[Theorem 3 and Sections 3--4]{Peres} used a nonstationary row
law and two-scale row sums to study deterministic carpet gauges.
The scale $n^{1/3}$ also occurs in branching random walk with absorption
\cite[Theorem 1.2]{Jaffuel}. We use no survival criterion from that
problem. Here the critical recurrence compares a path at $n$ and
$\lceil rn\rceil$. The cost of confinement at all intermediate times
decides equality.

Section~\ref{sec:upper} develops the covers and proves the cube-root
obstruction. Section~\ref{sec:transfer} transfers deterministic fast laws
to all admissible tuples. Section~\ref{sec:strict} proves the sampling
theorem by slowly changing the digit law.
Section~\ref{sec:drift} constructs the critical laws and determines a
logarithmic gauge transition. Section~\ref{sec:uniform} treats uniform
rows, including the dependence on the list distribution.
Section~\ref{sec:gauge} gives a sharp coefficient when each label has
mean count one. Section~\ref{sec:examples} evaluates the decisions.

\section{Covers and the cube-root obstruction}\label{sec:upper}

\subsection{Counting at the fastest scale}

Write $\pi$ for the normalized law in \eqref{mean}. The expected sum of
a function of the first $n$ labels over generation $n$ equals $M^n$
times its expectation under $\pi^n$, by induction. In particular for a
fixed slow word and a fast word $u$ of length $n$ the probability of at
least one copy is at most
\begin{equation}\label{clip}
             \min(1,\e^{W_n(u)}),\qquad
 W_n(u)=\sum_{i\le n}w(y_i,z_i).
\end{equation}
A prefix together with the extra rows up to $\elln$ specifies the fast
coordinates within $O(C^{-n})$. Filling the remaining slow rectangle
takes $O(C^{mn}/a^n)$ balls of diameter $O(C^{-n})$. All grid arguments
allow closed cells of bounded overlap. We do the counting on words, so
no choice of a preferred expansion at endpoints is needed.

For every fast empirical law $Q$ at $n$ the number of distinct full
prefixes is bounded by $\exp(n(\log a+h(Q)))$ and its expectation is
at most $\exp(n(\log M-D(Q\Vert P)))$. These follow from the multinomial
bound and the mean identity. For any $\epsilon>0$ the second bound holds
almost surely with an additional factor $\e^{\epsilon n}$ for all
large $n$ and all types, by Markov's inequality and the polynomial
number of types. Use a countable sequence $\epsilon\downarrow0$.

Every path has arbitrarily large $n$ for which the row entropy on
$(n,\elln]$ is at most the row entropy through $n$ plus $\epsilon$.
Otherwise concavity increases the latter by at least
$(1-1/r)\epsilon$ at every iteration $n\mapsto\elln$. At these good
times the number of row extensions is at most a polynomial times
$\exp((\elln-n)(b(Q)+\epsilon))$. The resulting cover at $n$ has
log cardinality at most
\[
 n\big[m\log C+\min\{h(Q),\log(M/a)-D(Q\Vert P)\}+(r-1)b(Q)\big]
       +O(\epsilon n+\log(n+1))
\]
for that type. Summing over types and using a limsup cover proves
$\dimH K\le p+\beta$. This settles the subcritical case.

We recall the precise slicing observation used below. For a gauge $G$
continuous and increasing near zero with $G(0)=0$, a cover of $E$ by
balls of diameters $\rho_i$ induces a cover of each section under a
Lipschitz map $F$ by those balls whose images contain the reading. Its
integrated $G$-cost is at most $O_F(\sum_i \rho_i^p G(\rho_i))$.
Taking meshes decreasing to zero and using Fatou proves the implication
from zero (respectively finite) $\HH^{\rho^pG(\rho)}(E)$ to zero
(respectively finite) $\HH^G$ on almost every section. We use only
doubling gauges, so ball covers suffice. For compact fibers the required
measurability follows by testing finite covers by rational open balls
with strict mesh and cost bounds, an open condition on the reading.
The estimate also works with measurable upper bounds from any specified
sequence of covers. Power gauges give the upper fiber assertion in
Theorem~\ref{thm:main}. With $G=1$ the lower limit of the section
counts is at least the cardinality of the section, by separating any
finite subset at sufficiently fine mesh. Thus finite $\HH^p$ gives
finite sections at volume-almost every reading.

We will need an every-level variant. For paths with empirical law
converging to $Q$, the extra row segment also has empirical law converging
to $Q_y$, by subtraction. For any $\epsilon>0$ these paths are covered
by countably many compact path sets, imposing sufficiently small closed
frequency tolerances at every $n\ge N$, then varying $N$. On each set
the preceding counts give, for all large $n$, at most
\begin{equation}\label{typcount}
                       C^{n(p+d(Q)+\epsilon)}
\end{equation}
balls of diameter $O(C^{-n})$. Use continuity of entropy and divergence
on the finite support. For $d(Q)\ge0$, integration of the counts and
summability show that at volume-almost every reading each such piece of
the fiber is covered eventually by at most $C^{n(d(Q)+2\epsilon)}$
of these balls. All these deductions are deterministic once the prefix
counts hold.

\subsection{The critical change of measure}

Suppose $f(t)=0$ at the minimum. Under independent $Q=Q_t$ symbols put
\[
 X_n=\sum_{i\le n}(\log q_{y_i}+b),\qquad
 F_n=r X_n-X_{\elln}-t W_n+\min(0,W_n).
\]
For any event $E_n$ specified by $n$ pairs and rows through $\elln$,
there is a cover of the corresponding realized points at mesh $O(C^{-n})$
whose expected $p$-cost is at most
\begin{equation}\label{cover}
                   K_0\,\E_Q[\one_{E_n}\exp(F_n)] .
\end{equation}
Indeed the $a^n$ slow words and the slow fillings above give cost
$O(C^{-n})$ per fast pattern before multiplying by \eqref{clip}.
Divide this cost by the $Q$-probability of the pattern. By \eqref{logQ} its log probability
is
\[
 tW_n-n\log C-r\sum_{i\le n}\log q_{y_i}
                          +\sum_{i\le\elln}\log q_{y_i}.
\]
The exponent after clipping is therefore $F_n+(\elln-rn)b$ apart from
the geometric constant. The last term is bounded. We allow all listed
row extensions whether or not they survive. In particular, the
minimum in \eqref{clip} is taken for each prefix \emph{before} summing.
Replacing it by either fixed choice would lose one side of the following
test when $W_n$ changes sign.

If $q$ is uniform and $0<t<1$, then $X_n=0$, $\lambda=0$ and $w$
is nonconstant by our convention. Hence $F_n\le-\min(t,1-t)|W_n|$.
The central limit theorem gives $\Prob_Q(|W_n|\le H)\to0$ for every
fixed $H$. The expected costs tend to zero, so Fatou gives
$\HH^p(K)=0$.

\subsection{The two signs and the cost of confinement}\label{sec:confine}

Assume now that $q$ is nonuniform, $\lambda=0$ and $w=k(\log q_y+b)$.
Set $\Dstar=\max\{r-tk,r+(1-t)k\}$. We have
\begin{equation}\label{Fmin}
 W_n=kX_n,\qquad F_n=\min(\Astar X_n,\Dstar X_n)-X_{\elln},
             \qquad \Astar\le r\le\Dstar .
\end{equation}
If the expected costs in \eqref{cover} sum over $n$, the images in $K$
of rays satisfying the events infinitely often have zero $\HH^p$ almost
surely, by the tails of the cover series. We shall discard only such sets,
using countably many deterministic restrictions.

The independent centered bounded increments of $X$ give
$\sup_n\E_Q\exp(c X_n^2/n)<\infty$ for some $c>0$, by integrating
Hoeffding's tail estimate. Discarding the events
$F_n\le c X_n^2/n-3\log n$ infinitely often leaves paths on which
eventually
\begin{equation}\label{rec}
 X_{\elln}\le \min(\Astar X_n,\Dstar X_n)-c X_n^2/n+3\log n .
\end{equation}
First, on every remaining path,
\begin{equation}\label{neg}
                         X_n\ge-H_0\log n\quad\text{eventually}
\end{equation}
for a fixed large $H_0$. Indeed when $v_n=-X_n/n>0$, the larger
coefficient in \eqref{rec} gives
\[
 v_{\elln}\ge \frac{n}{\elln}(\Dstar v_n+c v_n^2)
                  -\frac{3\log n}{\elln}
             \ge v_n+c_1 v_n^2-C_1\log n/n .
\]
Here $c_1=c/(r+1)$ works since $\Dstar\ge r$, $0\le\elln-rn<1$
and $v_n$ is bounded. For $n_0=n$, $n_{i+1}=\ell(n_i)$ we have
$r^i n\le n_i\le r^i(n+1/(r-1))$. Hence the sum of all the error
terms is at most $C_2\log n/n$. Starting above twice that value
keeps $v$ above half its starting value by induction. The sum of the
quadratic gains is then infinite, a contradiction.

Suppose $\Astar\le r^{1/3}$. Both signs in \eqref{rec} give
$X_{\elln}\le r^{1/3} X_n+3\log n$. For an arbitrary large $N$ take
$n=\lfloor N/r\rfloor$. Then $0\le N-\elln<r$ and increments are
bounded. For the positive part $X^+$ this gives
\[
 \frac{X_N^+}{N^{1/3}}\le
 \frac{X_n^+}{n^{1/3}}+O\left(\frac{1+\log N}{N^{1/3}}\right).
\]
Iterate backwards down to the path's starting scale. The sum of errors
is bounded independently of $N$, since in reverse order the indices
grow at least geometrically. Indeed the summands are
$O(N^{-1/4})$ and the last index lies in a fixed finite range for this
path. With \eqref{neg}, each remaining path
therefore satisfies $|X_i|\le H i^{1/3}$ for all $i\ge1$ for some
positive integer $H$.

Fix $H$ and let $E_n$ impose this bound through $n$. Under $Q$,
\begin{equation}\label{conf}
                  \Prob_Q(E_n)\lesssim_H \exp(-c_H n^{1/3}).
\end{equation}
Indeed in disjoint blocks of length $\lceil L_H n^{2/3}\rceil$
each increment must have modulus at most $2H n^{1/3}$. The variance per
step is positive. For fixed sufficiently large $L_H$, the central limit
theorem bounds each probability by $1/2$ for all large $n$. There are
at least $n^{1/3}/(4L_H)$ independent complete blocks eventually,
so $c_H=(\log 2)/(4L_H)$ works.
Apply \eqref{cover} again to $E_n\cap\{F_n\le c_H n^{1/3}/2\}$.
The costs are summable. All remaining paths in this class must satisfy
\[
             X_{\elln}\le r^{1/3}X_n-\tfrac12 c_H n^{1/3}
                \quad\text{eventually}.
\]
After division by $\elln^{1/3}$ we obtain
\[
 \frac{X_{\elln}}{\elln^{1/3}}
 \le \left(\frac{rn}{\elln}\right)^{1/3}\frac{X_n}{n^{1/3}}
       -\frac{c_H}{2(r+1)^{1/3}}
 \le \frac{X_n}{n^{1/3}}-\frac{c_H}{4(r+1)^{1/3}}
\]
eventually, since even for negative $X_n$ the rounding costs only
$O_H(1/n)$. Iteration contradicts the lower bound $-H$.
The countable union over $H$ proves $\HH^p(K)=0$,
including at exact equality. The backward bound alone would allow paths
in the corridor at equality. Estimate \eqref{conf} eliminates them.

\subsection{A gauge upper bound on the positive side}\label{sec:gupper}

When $r^{1/3}<\Astar<r$, put $\gam=\log_r\Astar$. For $c_0>0$ and
$v_0\in\R$ define, near $\rho=0$,
\begin{equation}\label{mixedg}
 G_{c_0,v_0}(\rho)=
 \exp\left(-\frac{c_0 u^{\gam}}{(\log u)^{v_0}}\right),
 \qquad u=\log_C(1/\rho).
\end{equation}
All gauges in the paper are extended monotonically away from zero.
For $v_0\le1$ the source has zero measure for $\rho^pG_{c_0,v_0}$
and almost every fiber of any Lipschitz output has zero measure for
$G_{c_0,v_0}$. To see this it suffices to take $v_0=1$.
After \eqref{neg}, $F_n\le\epsilon n^{\gam}/\log n$ must occur infinitely
often for each $\epsilon>0$. Otherwise \eqref{Fmin} gives, on division
by $\elln^{\gam}$, a decrease of at least $c'\epsilon/\log n$ in
$X_n/n^{\gam}$ up to $O(n^{-\gam})$, since $|X_n|=O(n)$.
Along the iteration the errors sum and the decreases diverge,
contradicting \eqref{neg}. Multiply \eqref{cover} for these events by
$G_{c_0,1}(O(C^{-n}))$ with $0<\epsilon<c_0$. The sum converges.
The discarded $\HH^p$-null part is harmless. Slicing and a countable
choice of coefficients prove the assertion. Section~\ref{sec:drift}
gives the other side of this transition.

\section{From a fast law to simultaneous densities}\label{sec:transfer}

We allow an arbitrary deterministic finite measure $\nu$ of mass at
most one on $S^{\N}$. In integrals $v$ denotes the coded fast point.
Cylinder restrictions are always on the symbolic side. Write
$P[u]=\prod_{i\le n}P(y_i,z_i)$ and $R_n(u)=\nu[u]/P[u]$.
For the empty word use $P[\varnothing]=1$.
Suppose that for some $1\le b_0<M$,
\begin{equation}\label{lik}
                  a^n\sup_{|u|=n}R_n(u)\lesssim b_0^n .
\end{equation}

\subsection{Weights on rays}\label{sec:weights}

Use child indices to regard all rays as elements of
$\{1,\ldots,D_0\}^{\N}$. At level $n$ assign a vertex with fast
word $u$ mass $M^{-n}R_n(u)$. For a fixed child-index cylinder, the
sum over its descendants is a nonnegative martingale from the depth
of that cylinder, by \eqref{mean}. Almost sure limits on all cylinders
are consistent and define a finite measure $\Gamma(\nu)$ on the surviving
paths. This part requires no bound \eqref{lik}. Domination of input
measures passes to the limits for any prescribed countable comparisons.

Here and below constants implied by $\lesssim$ are independent of
depth. At depth $i$, the child total of one parent is at most
$D_0 M^{-i-1}\sup R_{i+1}$ and its conditional mean is the parent's
weight. Its conditional second moment is at most their product.
Independence across parents and orthogonality of increments thus bound
the mean square tail from depth $k$ on each fixed cylinder of depth
at most $k$ by
\begin{equation}\label{var}
                O\left(\sum_{i\ge k} M^{-i-1}\sup R_{i+1}\right).
\end{equation}
The same bound applies to the sum of the tail variances over all
depth-$k$ cylinders, since the sum of the expected parent weights is
$\nu(S^\N)\le1$. Under \eqref{lik} the series has an exponentially
decreasing tail. Hence the expected label law of the limit is the
uniform product of slow digits times $\nu$, by testing finite words.
The expected sum of squared depth-$k$ cylinder masses tends to zero,
using also $M^{-k}\sup R_k$ at depth $k$. Thus the measure is atomless
on rays and is nonzero with positive probability if $\nu\ne0$.
The same mean and tail calculations hold for any restriction of $\nu$.

For $\nu=P^\N$ the argument with $R_n=1$ works whenever $M>1$, even
without \eqref{lik}. The probability of zero total mass is then a fixed
point of the offspring generating function, by independent descendant
trees. As the expectation is one, this probability equals the extinction
probability. In particular the generation sizes tend to infinity on
survival. Any construction with fixed success probability $\pi_0>0$
can be restarted below vertices. Given generation $n$ of size $Z_n$,
the chance of no successes there is $(1-\pi_0)^{Z_n}$. Bounding this by
$(1-\pi_0)^j$ on $Z_n\ge j$, then letting $n$ and $j$ tend to infinity,
shows that some restart succeeds almost surely on survival. We always
take countably many events for possible roots and prefix embeddings.

\subsection{A transfer criterion}\label{sec:criterion}

Let $\psi\ge0$ be smooth, compactly supported on $\R^2$ and of $L^2$
norm one. Set $\psi_j(v)=C^j\psi(C^j v)$,
$\widetilde\psi_j(v)=\psi_j(-v)$ and use the kernel
\begin{equation}\label{kernel}
 \Kcal(v,v')=1+\sum_{j\ge0} u_j
    (\psi_j*\widetilde\psi_j)(v-v'),\qquad 0\le u_j\le \exp(O(j+1)).
\end{equation}
The scalar case has all $u_j=0$. The summands without weights are
bounded by one, vanish for $|v-v'|>K_1 C^{-j}$, and are bounded below
by a positive constant on $|v-v'|\le c_1 C^{-j}$. Thus for
$u_j=C^{\alpha j}$, $\alpha>0$, the kernel is comparable to
$|v-v'|^{-\alpha}$ on the bounded transverse range. In general
$\Kcal/\rho\le\exp(O(J+1))$ for $\rho=|v-v'|\ge C^{-J}$.

\begin{prop}[Transfer]\label{prop:transfer}
In addition to \eqref{lik}, assume for some $c>0$, $0<\gamma\le1$ that
\begin{align}
 \sup_{|u|=n,v}\ \e^{-W_n(u)}
      \int_{[u]} \frac{\Kcal(v,v')}{|v-v'|}\,\dd\nu(v')
     &\lesssim \exp(-c n^\gamma),\label{prefix}\\
 \sup_v\int_{|v-v'|\le C^{-j}}
       \frac{\Kcal(v,v')}{|v-v'|}\,\dd\nu(v')
     &\lesssim \exp(-c j^\gamma).\label{global}
\end{align}
Then almost surely $\Gamma(\nu)$ gives zero mass to all affine
hyperplanes after coding. Every admissible distance image of this
measure has a density. On countably many localizations covering its mass,
the conditional measures over Lebesgue readings, projected to the
$v$-plane, have finite $\Kcal$-energy at almost every reading.
These conclusions also hold after any of the prefix embeddings.

On each compact regular chart with its specified cutoff, in the
transformed output coordinates below, the scalar densities $D_\omega$
satisfy
\begin{equation}\label{expnorm}
                    \E \sup_{\omega}\|D_\omega\|_2^2<\infty .
\end{equation}
Here $\omega$ ranges over the chart parameters. The bound is uniform
for input laws with common constants in the hypotheses.
\end{prop}

We prove the proposition in the rest of this section. For a finite
measure $\sigma$ on the fast plane its $\Kcal$-energy means
$\iint\Kcal(v,v')\,\dd\sigma(v)\,\dd\sigma(v')$.
The kernel in \eqref{global} gives
$\nu(B(v,C^{-j}))\lesssim C^{-j}\exp(-c j^\gamma)$, so every line
in the fast plane has zero mass by a ball cover. The mean spatial
measure, including any restriction to a fixed prefix, is consequently
null on every fixed hyperplane by the slow Lebesgue factor.
To make this simultaneous, consider $m+3$ rays in the product of the
unnormalized random measures. For rays separated at level $k$, condition
on the history down to that level, before sampling the lists there.
On each ordered choice of distinct vertices the conditional expected
product of the descendant measures factors into their first moments.
The factors are weighted prefix restrictions of the deterministic law.
By successive integration the coded points are affinely independent
almost everywhere for that product. Sum over vertices and $k$, and
use atomlessness on rays. Any hyperplane of positive mass would give
positive product mass to affinely dependent tuples. This proves the
first assertion.

\subsection{Charts and the coincidence formula}

Squaring the distances, subtracting the first square from the others
and inverting the slow minor give, after an invertible affine output
change,
\begin{equation}\label{chart}
 s=x+Rv,\qquad g(s,v)=q_0(s-Rv,v),\quad
 q_0(x,v)=(x-c_x)^T U_0(x-c_x)+(v-c_v)^T V_0(v-c_v).
\end{equation}
Initially $R=U^{-1}V$, $U_0,V_0$ are identity matrices and $c=c_0$.
For a prefix embedding the input is translated and rescaled by positive
diagonal factors. The slow matrix stays invertible, $R$ stays nonzero,
and $U_0,V_0$ become positive diagonal matrices. Choose a nonzero row
$R_{l,*}$. At the corresponding input point,
\[
 g_v=2V_0(v-c_v)-2R^TU_0(x-c_x),\qquad
 g_{v s_l}=-2(U_0)_{ll}R_{l,*}^T .
\]
The failures of $g_y g_z\det(g_v,g_{v s_l})\ne0$ lie in three proper
affine hyperplanes. This uses invertibility of $V_0$. Take countably
many compact parameter patches and small product boxes in $(s,v)$
with slightly larger boxes retaining uniform margins. Use nonnegative
smooth cutoffs $\ph(s,v)$ with interior support and smaller positive
regions covering the regular locus. Such a countable choice follows
from a countable box basis and continuity. Parameters have finite
dimension, with all needed derivatives bounded and Lipschitz in them
on each patch. We prove the estimates on one such chart.

For a full label word $d$ of length $n$ let $I_d$ be its slow box and
$u$ its fast word. In $(s,v)$ coordinates use the deterministic measure
\begin{equation}\label{cyl}
  \frac{a^n}{P[u]}\ph(s,v)\one_{I_d}(s-Rv)\,\dd s\,\dd(\nu|_{[u]})(v).
\end{equation}
Its image in $(s,g)$ is recorded together with transverse information.
First retain only the scalar $1$ and the finitely many functions
$\sqrt{u_j}\psi_j(\cdot-v)$, $0\le j\le J$, valued in copies of
$L^2(\R^2)$. Smooth in the last output with a compactly supported smooth
approximate identity. We take the $L^2$ limit in the output variables
before passing to the infinite direct sum. This order avoids any
finite-energy assumption on a single marked point.

For two words $d,d'$ of lengths $n,n'$ and fast parts $u,u'$,
fix $s_{\widehat l}$ (all $s$ except $s_l$)
and $v,v'$ with $\rho=|v-v'|>0$. Write
$D(s_l)=g(s,v)-g(s,v')$. The pair $(D,D')/\rho$ is obtained by
applying the two averaged gradient rows to $(v-v')/\rho$. Shrinking
the boxes, these rows are uniformly close to those of one invertible
matrix. Therefore either $|D|\gtrsim\rho$ throughout or
$|D'|\gtrsim\rho$ throughout, the latter whenever a zero is approached.
Here $D$ is affine in $s_l$. For mollifiers of widths
$\tau,\tau'$, integrating in the last output gives their cross-correlation
at $D(s_l)$. This kernel has integral one, support of width
$O(\max(\tau,\tau'))$ and height $O(1/\max(\tau,\tau'))$.
Its integral in $s_l$ is $O(1/\rho)$, by substitution in the derivative
case and because the larger width must be $\gtrsim\rho$ in the other case. At a relevant root the limit is evaluation divided by $|D'|$.

Consequently the Gram entry for the limiting density vectors $f_d,f_{d'}$
is
\begin{equation}\label{gram}
 \frac{a^{n+n'}}{P[u]P[u']}
 \int
 \left.
 \frac{\ph(s,v)\ph(s,v')\one_{I_d}(s-Rv)\one_{I_{d'}}(s-Rv')
            \Kcal(v,v')}{|D'(s_l)|}
 \right|_{D=0}
 \dd s_{\widehat l}\,\dd\nu|_{[u]}(v)\,\dd\nu|_{[u']}(v') .
\end{equation}
Use zero if there is no relevant root. At a boundary of $I_d$ in a
free coordinate, the equality is null by integration in that coordinate.
At an $l$-endpoint first fix $v,s_{\widehat l}$ and substitute the
endpoint plus $(Rv)_l$ for $s_l$. The equation for $v'$ is a regular
level curve since $|g_z|$ is bounded below. In our product box a strip
of width $\delta$ in the equation is covered by $O(1/\delta)$ balls
of radius $O(\delta)$, by monotonicity in $z'$ and bounded derivatives
in $y'$. Thus exact hits are null by \eqref{global}. Interchange the
points for the other endpoint. This argument allows arbitrary dependence
within the fast pair. Dominated convergence by \eqref{global} now applies
to two independently vanishing widths. It makes the smoothed vectors
Cauchy, and monotone convergence of the squared norms gives the infinite
vector and \eqref{gram}.

For later interpolation, change the parameters by at most $C^{-N}$.
The divided equation $D/\rho$ changes by $O(C^{-N})$ in $C^1$.
A relevant root moves by $O(C^{-N})$ on the larger chart, and the
smooth factors after removing $1/\rho$ change by the same order.
Cutoffs extended by zero handle entrances and exits. A changed slow
indicator imposes either a free strip of that width or, by substitution
at the endpoint, the level strip just described. The latter has mass
$O(\exp(-c' N^\gamma))$ by \eqref{global}. Discarding $\rho\le C^{-J}$
first gives for the change in any Gram entry through depth $n+1$
the bound
\begin{equation}\label{modulus}
 \exp(O(n+1))\left[
 \e^{-c' J^\gamma}+
 \e^{O(J+1)}\left(C^{-N}+\e^{-c' N^\gamma}\right)\right] .
\end{equation}
The prefactors in \eqref{gram} grow at most exponentially since $P$
is positive on $S$. The same form holds for sums of exponentially many
entries with coefficients at most exponential in $n$. In particular
these scalar functions of the parameters are continuous.

\subsection{Averaging the slow indicator}

Let $D_n$ denote the first $n$ letters of a sequence drawn under
$\pi^\N$, independently of any tree. For a prescribed prefix $D_k$, fix also the full fast word
$u$ to depth $n$. At a root in \eqref{gram} the point $s-Rv$ is
determined independently of the unspecified slow digits. The probability
of its belonging to $I_{D_n}$ is at most $2^m a^{k-n}$, including
endpoints. Drop the second indicator in the squared norm and integrate
over the bounded range of $s_{\widehat l}$. The result is at most
\[
 K_2 a^{n+k}\frac{R_n(u)}{P[u]}
 \sup_v\int_{[u]}\frac{\Kcal(v,v')}{|v-v'|}\,\dd\nu(v').
\]
One copy of $\nu[u]$ has been used for the outer integral.
Since $\e^{-W_n(u)}=(a/M)^n/P[u]$, \eqref{prefix} bounds the last
display by $O(a^k M^n R_n(u)\exp(-c n^\gamma))$.
Averaging $R_n$ over the fast continuation returns $R_k$, by summing
the cylinder masses over extensions. This average uses the mean law
$\pi$, even for lists with dependent siblings.
With $\epsilon_n=\exp(-c n^\gamma)$ we obtain
\begin{equation}\label{ave}
 H_n(d)=\frac{\|f_d\|^2}{M^n\epsilon_n},\qquad
       \E_\pi(H_n(D_n)\mid D_k)\le K_3 b_0^k
                    \quad(0\le k\le n)
\end{equation}
by \eqref{lik}. This is an averaged bound conditional on every earlier
prefix. No worst-direction estimate enters it.

\begin{remark}[Scales and phase]\label{rem:phase}
For independent transverse factors, a slope $t_0 C^\theta$,
$0\le\theta<1$, in $y+t_0 C^\theta z$ becomes
$t_0 C^{\theta+j\log B/\log C-h}$ on stripping $j$ row and $h$
column digits and rescaling by $B^j$. The normalized choice is
$h=\lfloor\theta+j\log B/\log C\rfloor$, including the initial phase.
Irrational scale rotations occur in the convolution theory of Nazarov,
Peres and Shmerkin \cite{NPS}. A uniform projection estimate of exponent
arbitrarily close to one would fail here in general. In bases $3,9$
with digits $\{0,1\}$ and $\{0,1,2\}$ the dimensions sum to more than one,
but the grouped sum at slope one has only digits $0,\ldots,6$ in base
$9$. Its scale-$9^{-n}$ collision probability, up to a fixed radius
factor, is at least $7^{-n}$ by Cauchy--Schwarz. Averaging at the root
avoids any arithmetic hypothesis.
\end{remark}

\subsection{Concentration on the tree}

We give the details that permit both an uncountable parameter family
and the expectation in \eqref{expnorm}. For a nonnegative terminal
function $H$ at depth $n$ let
$h_k=\E_\pi(H\mid D_k)\le K b_0^k$ and put
\[
              Y_k=M^{-k}\sum_{|v|=k} h_k(d_v).
\]
Here and in tree sums $v$ denotes a vertex and $d_v$ its full word.
This is a martingale. Given the history through generation $k$,
$Y_{k+1}$ is a sum of independent parent contributions in
$[0,d_k']$, where $d_k'=D_0 K(b_0/M)^{k+1}$, with total conditional
mean $Y_k$. The chord bound on the exponential gives, for $s d_k'\le1$,
\[
       \E(\e^{sY_{k+1}}\mid\F_k)
       \le\exp((s+K' d_k' s^2)Y_k).
\]
Iterating backwards from a fixed small $s_*>0$ keeps all arguments
at most $2s_*$, since $4K's_*^2\sum_k d_k'\le s_*$ and
$2s_*\sup_k d_k'\le1$ can both be imposed. Hence
$\E\exp(s_*Y_n)\le\exp(2s_*K)$ uniformly.

The vectors satisfy $f_d=\sum_i\pi(i) f_{di}$, with $i$
running over full labels. Indeed in \eqref{cyl} the extra factor of
$a$ and the new factor $1/P(y,z)$ cancel against $\pi(i)$. The child
restrictions partition the parent up to slow Lebesgue-null boundaries. The change $\Delta_n$ in
$M^{-n}\sum_{|v|=n} f_{d_v}$ is a sum of conditionally independent,
centered Hilbert vectors, one per parent. A bound on a parent term is
\[
 B_d=M^{-n}\left(\|f_d\|+(D_0/M)\max_i\|f_{di}\|\right).
\]
The squared maximum is bounded by a constant times the mean square
under $\pi$. Thus
\[
 \sum_{|v|=n}B_{d_v}^2\lesssim\epsilon_n M^{-n}\sum_{|v|=n}
 \left(H_n(d_v)+\E_\pi(H_{n+1}\mid d_v)\right).
\]
The terminal function in parentheses satisfies the preceding moment
hypothesis by \eqref{ave} and the tower property. Outside an event of
probability $O(\exp(-c_2\epsilon_n^{-1/4}))$, the sum of squared
bounds is $O(\epsilon_n^{3/4})$. This is a test on the current
generation. Given its history, the expected norm of $\Delta_n$ is at
most $(\sum B_{d_v}^2)^{1/2}$ by orthogonality. Changing one list changes
the norm by at most $2B_{d_v}$. The bounded differences inequality
(obtained by exposing the independent lists successively and applying
Hoeffding's lemma) therefore gives
\begin{equation}\label{tail}
 \Prob\{\|\Delta_n\|>\epsilon_n^{1/4}\}
       \lesssim \exp(-c_3\epsilon_n^{-1/4})
\end{equation}
for large $n$. No conditioning on future counts is involved.

In \eqref{modulus} take $J=\lceil n^{2/\gamma}\rceil$ and
$N=\lceil J^{2/\gamma}\rceil$. A mesh $C^{-N}$ net has log cardinality
$O(N+1)$. The sum expressing $\|\Delta_n\|^2$ has at most exponentially
many Gram entries because of bounded reproduction. The interpolation
error is at most $\exp(-c_4 n^2)$ for large $n$.
Thus \eqref{tail} controls the chart supremum at twice the stated
threshold with summable failure probabilities, even after multiplication
by $\exp(O(n))$. Deterministically the norm is at most $\exp(O(n+1))$
by \eqref{gram}, \eqref{global} and bounded reproduction. Consequently
\begin{equation}\label{sum}
 \sum_n\left(\E\sup_\omega\|\Delta_n\|^2\right)^{1/2}<\infty .
\end{equation}
Continuity of the squared norms makes the suprema measurable via
countable dense sets. We have almost sure summable changes simultaneously
on the chart. In particular the scalar norms of the partial sums
converge uniformly there, so their limiting supremum is measurable
on this event. The initial norm is bounded by \eqref{global} and
\eqref{gram}, so Minkowski's inequality gives \eqref{expnorm}, with a
measurable majorant if needed. Constants in this argument are uniform
when the input bounds are uniform.

\subsection{Identification on spatial fibers}

At depth $n$, the measure corresponding to the vector sum spreads each
weight by the uniform slow tail and the conditional $\nu$ tail. Before
localization these approximations converge weakly to the coded
$\Gamma(\nu)$, since masses of fixed earlier ray cylinders converge and
their spatial diameters tend uniformly to zero. Thus the scalar limit
is the density of the cutoff image. Disintegrate the cutoff measure
over that image and multiply the conditional probabilities by its density.
Let $\sigma_u$ denote their projections to $v$ at output $u$ in the
coordinates \eqref{chart}. Testing the $j$th component against continuous
output tests and smooth transverse tests identifies it with
$\sqrt{u_j}\,\psi_j*\sigma_u$. Indeed the finite-stage pairing integrates
the resulting continuous test against the original approximation.
Countable dense tests suffice for each fixed map. By Tonelli,
\[
 \int\iint\Kcal(v,v')\,\dd\sigma_u(v)\,\dd\sigma_u(v')\,\dd u<\infty .
\]
These are spatial measures carried on projections of the actual compact
fibers. Distinct names coding one point cannot supply a positive
separation. Countably many cutoffs cover all but the hyperplanes already
excluded. This proves absolute continuity globally. Inverting affine
output changes and passing between squares and distances preserves
the conclusions, by countable bi-Lipschitz exhaustion on the positive
orthant. The coordinate-zero part is volume null and carries no mass
under the absolutely continuous squared law. This proves
the assertions in local coordinates.

For a prefix embedding the calculation used the unscaled variable
$v$. We check the energy also in the embedded coordinates $Tv+b'$
with $T$ positive diagonal. For any $L>0$ and finite measure $\sigma$,
\[
 \sigma^{\otimes2}\{|v-v'|\le L\rho\}
 \lesssim_L \sigma^{\otimes2}\{|v-v'|\le c_1\rho\}.
\]
Indeed partition the plane into half-open squares of diameter
$c_1\rho$. Each square has boundedly many neighbors within $L\rho$,
and $2ab\le a^2+b^2$ reduces the count to pairs in the same square.
Use $L=K_1\|T^{-1}\|$ and $\rho=C^{-j}$ in each term of
\eqref{kernel}. The embedded energy is bounded by a fixed multiple of
the local energy, even for irregular weights. The other chart changes
only multiply the conditional at a regular reading by a finite Jacobian
factor. This proves Proposition~\ref{prop:transfer}.

We record two consequences for use below. If $\Kcal\gtrsim\rho^{-\alpha}$
near the diagonal, a finite-energy conditional has lower local dimension
at least $\alpha$ almost everywhere. Indeed the potential is finite at
almost every point, bounding its ball masses by a point-dependent
constant times $\rho^\alpha$. The same bound holds on lifting to the
spatial fiber since projection to $v$ is Lipschitz. If instead
$\inf_{|v-v'|\le\rho}\Kcal(v,v')\,G(\rho)\to\infty$, any nonzero such
conditional gives infinite $\HH^G$ on the fiber. Restrict to a
positive-mass subset of bounded potential, on which ball mass is
uniformly $o(G(\rho))$, and sum over a cover centered on that subset.
In particular an unbounded kernel tending to infinity at the diagonal
excludes atoms. When a full measure is exhausted by countably many
restrictions and positive cutoffs, these lower local dimension bounds
hold for the full conditional as well. For a fixed reading the restricted
conditionals over the same reference volume are submeasures (up to
bounded factors) of the full one. The differentiation theorem for finite
Borel measures on Euclidean space gives a positive finite limiting
ball-mass ratio at almost every point of each submeasure. Disintegration
and countable exhaustion cover almost every point of the full conditional.

\section{Strict laws and sampled readings}\label{sec:strict}

\subsection{A common estimate at both ranges of scales}

For a sequence $Q_i$ of positive fast laws write
\begin{gather*}
 H(n)=\sum_{i\le n} h(Q_i),\qquad B(n)=\sum_{i\le n} b(Q_i),\quad
 \Lambda(n)=\sum_{i\le n}\lambda(Q_i),\\
 G(n)=H(n)+B(\elln)-B(n)-n\log C .
\end{gather*}
In this section and the next, $G(n)$ denotes an information surplus.
The following estimates also apply when $Q_i$ are block types,
with arbitrary initial changes. Suppose for every compatible pattern of
$n$ pairs followed by rows through $l\ge n$ we have
\begin{align}
 \log\nu[\text{pattern}]&\le-H(n)-B(l)+B(n)+E(l),\label{pattern}\\
 |W_n-\Lambda(n)|&\le E(n)\quad\text{on supported prefixes},\label{approx}
\end{align}
where $E$ is nondecreasing. Write $E_1(j)=2E(\ell(j))+O(1)$, allowing
a fixed geometric constant. For a fast prefix $u$ of length $n$,
the logarithm of
\[
          C^j\e^{-W_n(u)}\,\nu([u]\cap B(v,C^{-j}))
\]
is at most
\begin{equation}\label{ranges}
 \begin{cases}
   -G(j)-\Lambda(n)+E_1(j),& j\ge n,\\
   -G(n)-\Lambda(n)+E_1(n),& 0\le j<n .
 \end{cases}
\end{equation}
In the first range drop the prefix inside the ball and use bounded grid
overlap for $j$ pairs and $\ell(j)$ rows. In the second \emph{retain}
the prefix, adding rows only to $l=\max(n,\ell(j))$. If $l>n$ only
boundedly many such row continuations meet the ball. The comparison is
\begin{align*}
 &H(n)+\Lambda(n)+B(l)-B(n)-j\log C\\
 &\qquad\ge G(n)+\Lambda(n)+(n-j)\log C-(\elln-\ell(j))\log B\\
 &\qquad\ge G(n)+\Lambda(n)-O(1).
\end{align*}
The case $n=0$ in the first range is the global ball bound.

In applying \eqref{ranges} we use increasing weights $u_j=\exp(U(j))$
with nonnegative $U$ and bounded successive differences. On the annulus
$C^{-j-1}<\rho\le C^{-j}$, $\Kcal/\rho\lesssim (j+1)C^j\e^{U(j)}$
by \eqref{kernel}. Hence a saving of at least $c j^\gamma$ in
$G(j)+\Lambda(n)-E_1(j)-U(j)$ for all $0\le n\le j$ and large $j$
proves \eqref{prefix} and \eqref{global}, with a smaller constant,
by summing the annuli. For $j<n$ use the saving at $(n,n)$, paying
only a polynomial factor. The scalar case uses $U=0$. For distances
above one use \eqref{lik}, which follows whenever
\begin{equation}\label{hl}
 \log\big((a/M)^n R_n(u)\big)
 \le-H(n)-\Lambda(n)+2E(n)\le -c' n+O(1).
\end{equation}
The global ball bound also excludes diagonal atoms.

\subsection{Product laws and exact dimensions}\label{sec:product}

For a full-support $Q$ with $d(Q)\ge0$, restrict $Q^\N$ to paths on
which, for every $n\ge N$, the three sums
\begin{equation}\label{typ}
 \sum_{i\le n}-\log Q(y_i,z_i),\qquad
 \sum_{i\le n}-\log Q_y(y_i),\qquad W_n
\end{equation}
are within $n^{2/3}$ of their means. These increasing events exhaust
the probability by Hoeffding and summation. Denote the unnormalized
restrictions by $\nu_N$. Subtraction of row sums at $l$ and $n$ bounds
the unrestricted probability of any compatible pattern and proves
\eqref{pattern}--\eqref{approx} with $E(l)=O_N(1+l^{2/3})$, $Q_i=Q$.
Since
\begin{equation}\label{hplus}
 h(Q)+\lambda(Q)=\log C-(r-1)b(Q)+L(Q)\ge\log B ,
\end{equation}
\eqref{hl} holds. The limit measures $\Gamma(\nu_N)$ increase to
$\Gamma_Q=\Gamma(Q^\N)$ almost surely. Indeed the unrestricted
cylinder martingales have limits with expected total at most one, while
the dominated restricted limits have expected totals increasing to one
by \eqref{var}. Testing finite words gives the mean law of $\Gamma_Q$.
It follows also that the restricted limits coincide with the actual
restrictions to the stated label events, by domination and equality
of expected masses there. The probability of zero total for $\Gamma_Q$
is the extinction probability by the fixed point argument, since all
child multipliers are positive.

For $d(Q)>0$ and $0<\alpha<d(Q)$ take $U(j)=\alpha j\log C$.
For $j\ge n$,
\begin{equation}\label{strictsaving}
 G(j)+\Lambda(n)-U(j)
 =(j-n)(J(Q)-\alpha\log C)+n(L(Q)-\alpha\log C)+O(1).
\end{equation}
This is a uniform linear saving. Proposition~\ref{prop:transfer} applies
for each restriction and each rational $\alpha$ in the range. Exhausting
gives simultaneous absolute continuity and conditional lower local
dimension at least $d(Q)$ almost everywhere.

By the strong law applied to the expected label measure, paths of
limiting type $Q$ have full $\Gamma_Q$ mass almost surely. For an upper local dimension bound, use \eqref{typcount} and its
every-level section estimate. Fix a reading outside the exceptional set
and its conditional probability $\mu$. On each of the countably many
pieces at most $C^{n(d(Q)+2\epsilon)}$ balls suffice eventually.
Those of $\mu$-mass less than $C^{-n(d(Q)+3\epsilon)}$ together have
summable mass over $n$. Thus at almost every point of the piece a ball
centered there of twice the covering diameter has at least this mass
eventually. Consecutive radii have bounded ratio. Taking
$\epsilon\downarrow0$ proves the conditional upper local dimension
bound $d(Q)$. This proves exact dimensionality. For the optimizer, almost every sampled fiber has a nonzero localized
conditional of finite $\alpha$-energy and hence dimension at least $\alpha$, for each rational $\alpha<\beta$ with
$\alpha>0$. The upper fiber bound and absolute continuity give equality
on a set of positive volume. It remains to compare which readings the laws see.

\subsection{Source dimension at equality}\label{sec:source}

For completeness, a second moment on cells gives $\dimH K\ge p+d(Q)$
even if $d(Q)=0$. Fix a restriction $\nu_N$ of positive mass.
At scale $C^{-j}$ specify the slow coordinates through
$h_i(j)=\lceil j\log C/\log A_i\rceil$, the pairs through $j$, and rows
through $\ell(j)$. Write $T$ for such a symbolic cell, and let $m_T$
be its deterministic mass under uniform slow digits times $\nu_N$.
At a vertex of depth $n$ the conditional expected contribution to
$\Gamma(\nu_N)(T)$ is zero on incompatibility. Otherwise it is
\[
 M^{-n}P[u]^{-1}\nu_N([u]\cap T_{\rm fast})
       \prod_i A_i^{-(h_i(j)-n)_+}.
\]
This follows by the same prefix expectation as in Section~\ref{sec:weights}.
The expression is bounded by $C^{-mj}\e^{-W_n(u)}
\nu_N([u]\cap T_{\rm fast})$ since $\prod_i A_i^{\min(h_i(j),n)}\le a^n$.
By \eqref{pattern}--\eqref{approx}, the negative logarithm of the fast
factor after $C^{-mj}$ is at least
\[
 \begin{cases}
 jh(Q)+(\ell(j)-j)b(Q)+n\lambda(Q), & n\le j,\\
 n(h(Q)+\lambda(Q))+(\ell(j)-n)_+ b(Q),&n\ge j
 \end{cases}
 \quad\text{up to }O_N(1+(n+j)^{2/3}).
\]
Both main terms are at least $j(1+d(Q))\log C-O(1)$, using
$h+\lambda\ge b$ in the second. For $n>\ell(j)$ there is in addition
a gain of at least $(n-\ell(j))\log B$. Thus the sum over $n\ge0$
of the uniform bounds on one vertex contribution is at most
$C^{-j(p+d(Q))+o(j)}$, by splitting at $2\ell(j)$ and summing the
exponential tail.

For the martingale of conditional expected cell masses the second
moment of a parent contribution at the next step is at most $D_0$
times the corresponding one-vertex bound times its conditional mean.
Summing the variances as in \eqref{var}, including the square of the
initial mass, gives
\[
     \E\sum_T \Gamma(\nu_N)(T)^2
          \le \sum_T m_T C^{-j(p+d(Q))+o(j)}
          \le C^{-j(p+d(Q))+o(j)} .
\]
Each grid cell has boundedly many neighbors within distance $C^{-j}$.
The inequality $2ab\le a^2+b^2$ gives the same estimate up to a constant
for the expected mass of spatial pairs at distance at most $C^{-j}$.
Summing shells yields finite $s$-energy almost surely for every rational
$0<s<p+d(Q)$. A nonzero measure of finite $s$-energy forces dimension
at least $s$ by the bounded-potential argument. Exhaust $N$ and take
the optimizer. This completes Theorem~\ref{thm:main}.

\subsection{Equivalence of the reading distributions}\label{sec:equiv}

Fix two strict full-support laws $Q^0,Q^1$. Strict concavity of entropy
and compactness give $J,L\ge4c>0$ on their segment for some $c$.
For $s\in\N$ interpolate by independent fast laws
\[
 Q_i^{(s)}=(1-\theta_i)Q^0+\theta_i Q^1,\qquad
 \theta_i=\min(1,\max(0,\eta\log(i/s))).
\]
For $s=\infty$ take $\theta_i=0$. At finite $s$ the product starts
with $s$ copies of $Q^0$ and becomes identically $Q^1$ after a finite
time. Let $\nu_{s,N}$ be the product restricted as in \eqref{typ} with
the corresponding position-dependent laws and expectations. All
summands are uniformly bounded. The omitted mass tends to zero uniformly
in $s$ as $N\to\infty$. At fixed $N$ these measures converge on each
cylinder to $\nu_{\infty,N}$ as $s\to\infty$, since restrictions through
time $s$ agree and the probability of a later violation tends uniformly
to zero.

We verify uniformity of the scalar transfer at fixed $N$.
The error in \eqref{pattern}--\eqref{approx} is $O_N(1+l^{2/3})$
independent of $s$. Equation \eqref{hplus} gives \eqref{hl}.
The row entropy is Lipschitz on the segment, and
$|\theta_i-\theta_j|\le\eta|\log(i/j)|$. Replacing all row entropies
up to $\ell(j)$ by $b(Q_j^{(s)})$ in the difference
$B(\ell(j))-rB(j)$ costs $O(\eta j)$ since
$\sum_{i\le\ell(j)}|\log(i/j)|=O_r(j)$ by integral comparison.
Therefore
\[
           G(j)=\sum_{i\le j} J(Q_i^{(s)})+O(\eta j+1).
\]
Choose $\eta>0$ small enough that for all $0\le n\le j$,
\[
 G(j)+\Lambda(n)\ge
 \sum_{i\le n}L(Q_i^{(s)})+\sum_{n<i\le j}J(Q_i^{(s)})-cj-O(1)
 \ge 3cj-O(1).
\]
The row correction could be linear with an uncontrolled coefficient
for an abrupt switch. Now \eqref{ranges} proves the scalar hypotheses
uniformly. In particular, on each chart,
\begin{equation}\label{uniformswitch}
             \sup_s \E \sup_\omega\|D_{s,N,\omega}\|_2^2<\infty
\end{equation}
for the localized transformed densities of $\Gamma(\nu_{s,N})$.
The supremum over switch times is outside the expectation.

We give the limit argument since a weak limit of absolutely continuous
measures alone would not control the relevant null sets.
For each fixed child-index cylinder the masses converge in $L^2$ of
the tree probability space to the mass for $s=\infty$. To see this, truncate at
generation $k$ past that cylinder, use finite-word convergence at $k$,
then use \eqref{var} uniformly to send $k$ to infinity.
Along a deterministic subsequence the measures therefore converge
almost surely on all ray cylinders, hence weakly by compactness.
On this event Fatou applied to \eqref{uniformswitch} gives a finite
liminf of the squared chart supremum almost surely. Pass on each chart
to a further subsequence bounded in that supremum. For every parameter
on the chart, the localized measures converge weakly by continuous coding
and localization. The corresponding densities converge weakly in $L^2$
on a common bounded output box, since continuous tests are dense there.
This last inference holds deterministically for all the parameters.

At each finite switch time $\nu_{s,N}\le K_s (Q^1)^\N$ with finite
$K_s$, since only finitely many factors differ and $Q^1$ has full
support. Thus $\Gamma(\nu_{s,N})\le K_s\Gamma_{Q^1}$.
For each map, test the weak $L^2$ limit by the indicator of any
$F\push\Gamma_{Q^1}$-null Borel set in transformed coordinates,
intersected with the box. For such a set $A$ the test $\one_A$ belongs
to $L^2$, and along the bounded subsequence
\[
 \int_A D_{\infty,N,\omega}\,\dd u
   =\lim_s \int_A D_{s,N,\omega}\,\dd u=0 .
\]
No uniform bound on $K_s$ is needed. Countable chart exhaustion,
hyperplane nullity and inversion of the output changes yield
$F\push\Gamma(\nu_{\infty,N})\ll F\push\Gamma_{Q^1}$.
Exhaust $N$ to get $F\push\Gamma_{Q^0}\ll F\push\Gamma_{Q^1}$ and
reverse the roles. Taking countably many pairs and including the
full-support optimizer transfers its almost sure whole-fiber lower
bound to every law in the collection. The upper bound holds by absolute
continuity and Theorem~\ref{thm:main}.

\subsection{The population at zero sampling surplus}\label{sec:singular}

If $d(P)<0$, \eqref{typcount} gives a full population carrier of
dimension less than $p$, for any $\beta$. Suppose $d(P)=0$. Compare the two
costs in \eqref{clip} with the pattern probability under $P^\N$ as
in \eqref{cover}. Their logarithms, up to a fixed additive constant, are
\begin{align*}
 U_n&=-n\log C-\sum_{i\le n}\log P(y_i,z_i)
                         -\sum_{n<i\le\elln}\log P_y(y_i),\\
 V_n&=n\log(M/a)-n\log C-\sum_{n<i\le\elln}\log P_y(y_i).
\end{align*}
Their means are $nJ(P)+O(1)$ and $nL(P)+O(1)$. Choose one whose linear
mean is zero. When $\beta>0$ its variance is $\gtrsim n$.
Otherwise in the first case
both the pair law and the row law are uniform, so $P$ maximizes $J$.
In the second the row law is uniform, so $P$ maximizes $L$ by the
divergence formula. Either conclusion contradicts $\beta>0$.
When $\beta=0$ and $q$ is nonuniform the same variance bound holds.
Indeed $d(P)=\beta$ implies $P=Q$ by uniqueness, and in either cost
the independent extra row segment contributes
$(\elln-n)\Var_q(\log q_y)$ to the variance.

Take $n_{i+1}=n_i^3$, $n_1\ge2$, and omit the centered summands through
$\ell(n_{i-1})$ at time $n_i$. The omitted quantity is uniformly
$o(\sqrt{n_i})$. The remaining centered sums are independent across
$i$ and have a probability bounded away from zero of being below
$-2c\sqrt{n_i}$ for a fixed $c>0$, by the central limit theorem for
bounded independent summands of linearly growing total variance.
Thus the chosen log cost is below $-c\sqrt{n_i}$ infinitely often
on a $P^\N$-full set. The corresponding restricted covers have expected
$p$-cost $O(\exp(-c\sqrt{n_i}))$, which is summable. Their limsup
carries the population by the mean law and has zero $\HH^p$ almost
surely. This finishes Theorem~\ref{thm:sample} and proves the
nonuniform assertion of Corollary~\ref{cor:boundary}.

\section{Critical measures for nonuniform rows}\label{sec:drift}

We return to the critical optimizer of Theorem~\ref{thm:crit} with
nonuniform $q$. Then
\[
       J=-t\lambda\ge0,\qquad L=(1-t)\lambda\ge0 .
\]
In the affine case with $\lambda=0$ assume $\Astar>r^{1/3}$ and
put $\gam=\log_r\Astar$. If $\lambda\ne0$ or $w$ is not affine in
$\log q_y$, put $\gam=1$.
We establish the following more precise conclusions.

\begin{theorem}[Critical fiber gauges]\label{thm:mixed}
Under the preceding hypotheses, for each $0<s<\gam$ a probability
carried by $K$ gives absolutely
continuous reading laws simultaneously for every admissible tuple,
with infinite Hausdorff measure for the gauge
$\exp(-(\log_C(1/\rho))^s)$ on almost every fiber under these laws.
When $1/3<\gam<1$, the gauges \eqref{mixedg} give zero measure on
volume-almost every fiber for $v_0\le1$, and infinite measure on a
positive-volume set of fibers for $v_0>1$, for each $c_0>0$.
\end{theorem}

\subsection{Changing the two entropies}

Choose a real vector $u$ on $S$ with $\sum u=0$ and
$u\cdot\log q_y=1$. Write $\kappa=u\cdot w$.
If $\lambda=0$ and $w$ is not affine in $\log q_y$, impose also
$\kappa=0$, possible by linear independence modulo constants.
In the affine case $\kappa=k$. If $\lambda\ne0$ any such $u$ suffices.
By \eqref{logQ} the directional derivatives of $h,b,\lambda$ at $Q$
are $r-1-t\kappa,-1,\kappa$, respectively.

We first take $D(n)=n^\gamma$ with $1/3<\gamma<\gam$ and $D(0)=0$.
For the refined assertion we will also take
$D(n)=n^{\gam}/(\log n)^d$ for large $n$, with $1/3<\gam<1$ and
$d>0$. In this latter construction denote $\gam$ by $\gamma$ in error
estimates. Modify finitely many terms so that $D$ is increasing from zero.
We describe a fast law whose cumulative changes of the three quantities
are their derivatives times $D(n)$ with sufficiently small errors.

Partition the digits into consecutive blocks of lengths $j^2$ with
endpoints $n_j=\sum_{i\le j} i^2$, $n_0=0$. On block $j$ choose a
type $Q_i$ (constant on the block) within $O(j^{-2})$ in each entry of
\[
                   Q+u\,\frac{D(n_j)-D(n_{j-1})}{j^2}.
\]
For all large $j$ this follows by rounding counts and distributing the
remainder, since $Q$ is positive and the perturbation tends to zero.
For finitely many initial blocks choose arbitrary types on $S$.
Independently for each block take a uniform word of that exact type
subject to the following condition. At every initial segment the count
of each symbol differs from its length times the type frequency by at
most $K j\sqrt{\log(j+1)}$.

To see this is possible, under independent draws from the type its
exact count event has probability at least $(j^2+1)^{-|S|}$. Indeed
the mean counts are a mode of the multinomial law, as can be checked
by moving one count from an excessive coordinate to a deficient one.
There are at most $(j^2+1)^{|S|}$ types. Hoeffding and a union bound
over all symbols and partial lengths give failure probability at most
$2|S|j^2(j+1)^{-2K^2}$, smaller than half the type bound for large $K$.
Increase $K$ for the initial blocks. Conditional on the count event
all words are equiprobable. This proves that the selected law $\nu$
costs at most a polynomial per intersected block compared with the
independent product of the $Q_i$.

Consequently \eqref{pattern} and \eqref{approx} hold with
\begin{equation}\label{blockerr}
                       E(l)=O((l+1)^{1/3}\log(l+2)).
\end{equation}
Indeed at most $O((l+1)^{1/3})$ blocks are charged. On a compatible
pattern the log product probability of full pairs equals minus the
sum of their entropies on complete blocks. At the cut block the
count errors cost $O((l+1)^{1/3}\sqrt{\log(l+2)})$ since positive
log probabilities are uniformly bounded in modulus. Row counts on
the extra segment follow by summing over the columns and subtracting
prefix counts at its ends. There are at most two cut blocks there.
The same estimate for the sum of $w$ gives \eqref{approx}. This
control within a block is needed since a block itself can have length
of order $n^{2/3}$.

\subsection{The savings at every prefix}

Up to time $n$ the sum of the perturbations is
$uD(n)+O(1+n^{1/3}+n^{\gamma-1/3})$. Indeed the rounding costs a
bounded amount per block, while interpolation across the last block
costs $O(1+n^{\gamma-1/3})$ by the derivative bound $O(n^{\gamma-1})$.
The individual perturbations are $O(i^{\gamma-1}+i^{-2/3})$ at
position $i$. The sum of their squares is
$O(1+\log(n+1)+n^{\max(0,2\gamma-1)})$. Taylor expansion on the
eventual interior of the simplex therefore gives
\begin{align}
 H(n)&=nh+(r-1-t\kappa)D(n)+o(D(n)/\log n),\nonumber\\
 B(n)&=nb-D(n)+o(D(n)/\log n),\label{taylor}\\
 \Lambda(n)&=n\lambda+\kappa D(n)+o(D(n)/\log n).\nonumber
\end{align}
The strict inequalities $1/3<\gamma<1$ make all the displayed errors,
including \eqref{blockerr}, $o(D(n)/\log n)$ for either drift. We have
\eqref{hl} by \eqref{hplus}. For $D(n)=n^\gamma$ define
\[
 a_1=r-r^\gamma-t\kappa,\qquad
 a_2=r-r^\gamma+(1-t)\kappa .
\]
Then $G(n)=nJ+a_1 n^\gamma+o(n^\gamma)$ and
$G(n)+\Lambda(n)=nL+a_2 n^\gamma+o(n^\gamma)$.
If $J=0$ we have $a_1>0$, and if $L=0$ we have $a_2>0$.
Indeed for $\lambda>0$ one has $t=0$ and for $\lambda<0$ one has
$t=1$. When $\lambda=0$ the smaller coefficient is either $r-r^\gamma$
or $\Astar-r^\gamma$, both positive in the respective cases.

The simultaneous lower bound needed in \eqref{ranges} is
\begin{equation}\label{margin}
 G(j)+\Lambda(n)
 =(j-n)J+nL+a_1 j^\gamma+\kappa n^\gamma+o(j^\gamma)
                   \ \gtrsim j^\gamma,\qquad 0\le n\le j .
\end{equation}
The error is uniform since the running maximum of an $o(n^\gamma)$
error through $j$ is $o(j^\gamma)$. If $J=L=0$, the coefficient of
$j^\gamma$ is a convex combination of $a_1,a_2$ with second weight
$(n/j)^\gamma$. If $J=0<L$, then $nL+\kappa n^\gamma$ is bounded
below. If $L=0<J$, use continuity at $n/j=1$ and $a_2>0$ near that
endpoint, and the linear term $(j-n)J$ on its complement.

Taking $U(j)=c_0' j^\gamma$ with $c_0'>0$ sufficiently small gives
\eqref{prefix} and \eqref{global} by \eqref{ranges}, including all
$j<n$. The measure of Section~\ref{sec:weights} has a successful
restart almost surely on survival. Normalize the first success in a
fixed enumeration. Proposition~\ref{prop:transfer} and a single term of
\eqref{kernel} at a scale a fixed number of steps coarser than $\rho$
give infinite measure for the gauge of Theorem~\ref{thm:mixed} for all
$s<\gamma$. Prefix rescaling is bi-Lipschitz and fixed factors in radii
do not change these conclusions. The dimension upper bound is zero at
almost every reading seen by this measure. Since a countable set has
zero measure in every gauge tending to zero, these fibers are uncountable.
A countable sequence $\gamma\uparrow\gam$ suffices.

For the refined assertion let $r^{1/3}<\Astar<r$ and $v_0>1$.
Choose $0<d<v_0-1$ and the logarithmically reduced drift above.
Now $J=L=0$, $\kappa=k$, and for $0\le n\le j$,
\begin{align*}
 G(j)+\Lambda(n)
  &=(r-tk)D(j)-D(\ell(j))+kD(n)+o(D(j)/\log j)\\
  &\ge \Astar D(j)-D(\ell(j))+o(D(j)/\log j).
\end{align*}
This uses monotonicity of $D$ for either sign of $k$. Since
$\Astar=r^{\gam}$, expansion of $(\log j+\log r)^{-d}$ gives
\[
 \Astar D(j)-D(\ell(j))\sim
           \Astar\,d\log r\,D(j)/\log j .
\]
The rounding error is $O(D(j)/j)$. Use
$U(j)=c_0'D(j)/\log j$ eventually with sufficiently small $c_0'>0$.
All transfer bounds hold with any fixed positive decay power below
$\gam$. The kernel itself retains the stronger weight, which dominates
$1/G_{c_0,v_0}$ by a factor tending to infinity for every $c_0>0$.
This proves the infinite-measure assertion. Rational $d$ suffice for
all $v_0>1$. Together with Section~\ref{sec:gupper} this proves
Theorem~\ref{thm:mixed} and finishes the nonuniform case of
Theorem~\ref{thm:crit}.

\section{Uniform optimizing rows and the role of lists}\label{sec:uniform}

Assume $q$ uniform and $\beta=0$. Section~\ref{sec:upper} dealt with
interior minima. At $t=1$ the row marginal of $P$ is uniform and
\eqref{pressure} gives
\begin{equation}\label{balanced}
 H_*=C^{1-d_y},\qquad g_0=aR_0,\qquad M=g_0 H_*.
\end{equation}
A group consists of a fixed slow digit vector and row, ignoring the column. Each of the $g_0$ groups
has mean count $H_*$. We first handle lists at this mean, then use
the balanced construction also for $t=0$.

\subsection{Covering excess copies}

At a depth-$n$ vertex, filling slow digits through $h_i(n)$ and rows
through $\elln$ as in Section~\ref{sec:source} takes
\[
             D_n'=\prod_i A_i^{h_i(n)-n}R_0^{\elln-n}
 \quad\text{cells with}\quad C^{-pn}D_n'\asymp M^{-n}.
\]
Constants are independent of $n$. If some group count fluctuates, it
has positive probability of taking a value $b_0'>H_*$.
Fix a block length $J$. At an active vertex require exactly this many
children of the chosen group, recursively at every matching parent
for $J$ levels. The probability $\pi_J$ of success is fixed and positive.
Stop just the $(b_0')^J$ matching descendants on success. All other
depth-$J$ descendants continue as active vertices.

Start sufficiently deep that every completion at scale $C^{-n}$ fixes
at least $J$ further digits in each slow coordinate and row. The stopped
descendants together then cost at most $O(M^{-n}g_0^{-J})$ in $p$-cost,
since their next $J$ groups are prescribed and the column is already
confined to one interval at this scale. Relative to their total weight
$(b_0')^J M^{-n-J}$ this is $O((H_*/b_0')^J)$, with absolute geometric
constant independent of $J$. The expected active weight at successive
fresh blocks is multiplied by $1-\pi_J(b_0'/M)^J$. Indeed before
stopping the expected descendant weight equals the initial weight.
The expected total stopped weight is at most one, and the remainder
after any finite number of trials can be covered at bounded cost per
unit active weight. At any prescribed mesh cutoff, start sufficiently
deep, let the number of trials tend to infinity, then let $J$ grow.
The expected Hausdorff content at that cutoff is zero.
Thus $\HH^p(K)=0$ almost surely.

If a fixed full label has positive probability of count $b_1\ge2$,
use the same argument with that full label at every matching parent.
All successful descendants now fit one depth-$(n+J)$ prefix, giving
cost ratio $O(b_1^{-J})$. This proves the same nullity.
Consequently we need only consider lists in which each group always
contains exactly $H_*$ distinct columns. In particular $H_*$ is an
integer. At $d_y=1$ this means one child per group. At $d_y=0$ there
is one row and $H_*=C$, so all columns must occur once per slow digit.
Conversely these are exactly the endpoint list tests in the theorem.

\subsection{Balanced lists with a fractional row dimension}\label{sec:balanced}

Suppose $0<d_y<1$ and the lists are balanced as just described.
Order the columns within each group. On any such tree use the ray
probability $\mu$ obtained by independent uniform choices of slow
digits, row and column index in $\{1,\ldots,H_*\}$ at every step.
The approximate cells prescribe the slow digits to $h_i(n)$, rows
to $\elln$ and indices to $n$. They form nested partitions, have
diameter $O(C^{-n})$ after coding, and have mass
\begin{equation}\label{balmass}
            \prod_i A_i^{-h_i(n)} R_0^{-\elln}H_*^{-n}
                       \asymp C^{-pn}.
\end{equation}
The first $n$ full digits determine the indices by distinctness.
A ball of radius $C^{-n}$ therefore meets only boundedly many such
grid cells. The mass bound and the reverse counting cover yield
$0<\HH^p(K)<\infty$.

Here is a geometric argument for null distance volume. First fix a list
of positive probability and a group in it with column set $D$ of size
$H_*$. On a deterministic subsequence
$\theta_n=C^n B^{-\elln}\to\theta\in[1/B,1]$. For each fixed length
$J$ use disjoint trials starting at depths of this subsequence. Require
the sampled ray to choose that group for $J$ steps and all matching
parents in those steps to have the specified list. Under the joint
tree and path law, conditionally on the past the success probability
is a fixed positive number depending only on $J$. The trials succeed
infinitely often almost surely, by iterating the conditional failure
bound. Fubini and countability give a single event on which for
$\mu$-almost every ray this holds for every $J$, before any tuple is
chosen.

Let $Y$ be the base-$B$ set of represented rows and $Z_D$ the base-$C$
set with digits $D$. The product $\theta Y\times Z_D$ has finite
$\HH^1$ by counting at scale $C^{-n}$, since
$d_y+\log_C H_*=1$. Both coordinate projections have length zero.
It is purely $1$-unrectifiable, since the area formula on a rectifiable
piece would make both coordinate components of its unit tangent vanish
almost everywhere there. By the planar Besicovitch--Federer projection
theorem (also a special case of \cite[Theorem 1.2]{HJJL}),
\begin{equation}\label{exception}
                 \LL^1(\tau\theta Y+ Z_D)=0
        \quad\text{outside a fixed null set of slopes }\tau .
\end{equation}

We verify that for each admissible tuple the slope $g_y/g_z$ avoids
this null set at $\mu$-almost every regular point. For every such tree,
the conditional column law given all slow digits and rows has no atoms
by distinctness and $H_*>1$. The remaining coordinates are independent
and diffuse. Hence every affine hyperplane has zero mass by successive
integration. Fix the rows, indices and all slow coordinates except
$x_l$ for a nonzero row of $R$. The function $z(x_l)$ has derivative
zero at Lebesgue-almost every $x_l$. Indeed for
$0<\epsilon<\log(C/A_l)$ the distance to the depth-$n$ grid is
eventually at least $A_l^{-n}\exp(-\epsilon n)$ by summability.
An increment below this bound preserves $n$ column digits. Taking the
largest such $n$ shows the difference quotient tends to zero.
Consequently at regular points the slope as a function of $x_l$ has
nonzero derivative almost everywhere there, by
$\det(g_v,g_{v s_l})\ne0$.

We use the elementary fact that on a differentiability set with invertible
derivative, a map between Euclidean spaces of equal dimension has a
Lipschitz inverse on countably many pieces covering that set. Bound the
least singular value below by $1/j$, impose an error at most
$|h|/(2j)$ in the linear approximation for $|h|<1/k$, and subdivide
into sets of diameter below $1/k$. Thus a null set has null preimage
on this locus. Fubini in the other choices proves the slope assertion
for each tuple on the same tree.

For almost every ray with these properties take successful lengths
$J\to\infty$ and depths $n\to\infty$ large enough that its approximate
cell fixes all the next $J$ groups. Translate by grid origins and
multiply by $C^n$. The cell lies within distance
$O(C^{-J}+|\theta_n-\theta|)$ of
\[
                      [0,1]^m\times\theta Y\times Z_D .
\]
Indeed the first $J$ column digits after $n$ all belong to $D$ for
every path in the cell. In the derivative of \eqref{chart} at the
sampled point subtract the $g_s$ linear combination of the first
outputs from the last. Its final component is then
$g_z(\tau\,\dd y+\dd z)$. By \eqref{exception} the compact linear
image of the displayed product has volume zero. Taylor approximation
on the cell, up to an output translation, places the rescaled image
in shrinking neighborhoods of that compact null set. Thus the image
volume is $o(C^{-pn})$ along the selected cells.

Stop at the first nested cells with image volume at most $\epsilon$
times their mass. They are disjoint symbolically and cover almost every
ray. A null exceptional set has null image since it is covered by
symbolic open sets of arbitrarily small mass, each decomposable into
disjoint cells of arbitrarily fine maximum mesh. These cells form a
basis and \eqref{balmass} bounds their diameter to the power $p$ by a
constant times their mass. The total image volume is at most $\epsilon$.
Sending $\epsilon$ to zero and undoing the output changes proves the
claim. The only random recurrence event in this proof was chosen
independently of the tuple.

\subsection{Full faces and the deterministic constraint}

For balanced lists at $t=1$, if $d_y=0$ the full $(x,z)$ cube is
present at a fixed $y$. If $d_y=1$, the full $(x,y)$ cube is present
and, away from grid ambiguities, lifts to a graph $z=z(x,y)$.
This graph function has derivative zero almost everywhere. Use the grid
argument above simultaneously in the $m+1$ base variables with threshold
$B^{-n}\exp(-\epsilon n)$ for $0<\epsilon<\log(C/B)$. The sum of the
bad volumes is finite and preserving $n$ digits bounds the oscillation
by $C^{-n}$.

In either case let $u$ denote the full variable, $z$ or $y$ respectively.
The Jacobian determinant of the lifted map to $(s,g)$ in the base
variables is $g_u$ up to sign, by elimination of the $s$ terms.
By \eqref{chart} this is affine in $(x,u)$ with nonzero coefficient
of $u$, even if the corresponding column of $R$ vanishes. It is
nonzero almost everywhere. On the graph this uses diagonality of
$V_0$, so $g_y$ at $(x,y,z(x,y))$ is independent of the value of $z$.
By the inverse-on-pieces argument, every null set of readings has
null preimage in the base, discarding grid ambiguities of base volume
zero. This also holds for the distances themselves since squaring is
Lipschitz on the bounded output range for each tuple. Here $Q_1=P$
and every list has the same length with one child per base digit
vector. Thus the base marginal of $\Gamma_Q$ is Lebesgue measure on
the full cube. This proves absolute continuity and positivity at $t=1$.

At $t=0$ uniform $q$ requires equal row sizes $N$ and
$R_0 N^{1/r}=B$. Thus $N=C^{1-d_y}$. If $0<d_y<1$, take the
deterministic tree listing every allowed label once. This is a balanced
tree of the kind treated in Section~\ref{sec:balanced}, with its own
mean $aR_0 N$. Its compact set contains every realization under
consideration, so the same distance nullity holds. This reduction uses
no property of the given conditional column probabilities.

At $d_y=0$ or $1$ the deterministic support is respectively the full face
or a graph with one column digit per row. The variable $u$ above has
base $D=C$ or $B$, respectively. A Lebesgue-typical target $(x,u)$
has independent uniform digits, prescribing a unique full label
at each step. Along this target the numbers of matching descendants
form a branching process in a fixed varying environment with means
$m_i=\exp(w(y_i,z_i))$. The mean log growth for a random target is
$\lambda$, since $Q_0$ is uniform on pairs. If $\lambda=0$ then
$w$ is nonconstant by convention. The product $P_n'=\prod_{i\le n}m_i$
has liminf zero almost surely, by the following excursion argument. Independent blocks
ending at $n_{i+1}=n_i^3$ have a fixed positive chance of a negative
fluctuation of order $\sqrt{n_{i+1}}$ by the central limit theorem.
These excursions occur infinitely often and dominate all
earlier terms. The first moment bounds the probability of matching indefinitely by
$\inf_n P_n'=0$. Fubini gives zero marginal volume almost surely.
For clarity, distinct $(x,u)$ prefix rectangles from infinite paths
form decreasing unions whose intersection is the marginal by compactness.
Each lifted rectangle costs at most a constant times its base volume in
$p$-cost at mesh $O(D^{-n})$, since the remaining coordinate is fixed
or confined to length $C^{-n}$. Thus $\HH^p(K)=0$.

If $\lambda>0$, $P_n'$ grows exponentially for almost every target
$b'=(x,u)$. Let $Z_n(b')$ count the matching vertices and put
$Y_n(b')=Z_n(b')/P_n'$. For a fixed target this is a mean-one
martingale in the tree. If the variance for one matching parent
at step $n$ is $\sigma_n^2$, independence between parents gives
\[
 \E (Y_n(b')-Y_{n-1}(b'))^2
      =\frac{\sigma_n^2}{m_n^2 P_{n-1}'}\lesssim 1/P_{n-1}' .
\]
The means have a positive minimum and the lists are bounded. Thus for
almost every target there is an $L^2$ limit in the tree variable with
mean one. The joint almost sure limit $Y$ has integral one over trees
and targets by Fubini. Nonnegativity and equality of the integrals
give joint $L^1$ convergence, since $\min(Y_n,Y)\to Y$ in $L^1$.

This limit is the base density of $\Gamma_{Q_0}$. Indeed $Q_0$ is
uniform on the $D$ fast pairs, and spreading each depth-$n$ weight
uniformly over its base rectangle gives density
\[
         (aD)^n M^{-n} D^{-n} Z_n(b')/P[u_n]=Y_n(b'),
\]
where $u_n$ is the prescribed fast word. These measures converge
weakly almost surely to the base marginal by cylinder convergence.
Along a deterministic subsequence they also converge in $L^1$ of the
base almost surely by the joint estimate. By Section~\ref{sec:product}
the limit has positive mass on survival. The lifted map just analyzed
therefore gives absolutely continuous, nonzero reading laws for every
admissible tuple.

In all the positive uniform cases the paths with a given depth-$n$
base word lie in its rectangle with thickness at most $C^{-n}$ in
the remaining coordinate. We count by base words, including both
expansions at a shared endpoint. Filling at mesh $O(D^{-n})$, where $D$ is the full
variable's base, costs at most a constant times its base volume.
Summing once per distinct base rectangle gives finite $\HH^p(K)$.
Positivity follows from positive image volume, and the counting
version of slicing gives finite fibers. Finally, if $P\ne Q$, then
$d(P)<0$ by uniqueness, so Section~\ref{sec:singular} applies.
This completes Theorem~\ref{thm:crit} and Corollary~\ref{cor:boundary}.

\section{A sharp gauge when each label has mean count one}\label{sec:gauge}

Assume that $M=a|S|$, $P$ is uniform on $S$, the $N_y$ are nonconstant
and $\sum_y N_y^{1/r}=B$. Thus $w=0$, $f=0$ and
$q_y=N_y^{1/r}/B$. Put
\begin{gather*}
 e_y=\log N_y,\qquad \bar e=\E_q e,\qquad V_e=\Var_q(e)>0,\quad
 \lambda_*=\frac{V_e(\log r)^2}{2r},\\
 G_\lambda(\rho)=\exp\left(-\frac{\lambda u}{(\log u)^2}\right),
 \quad u=\log_C(1/\rho)
\end{gather*}
for $\lambda>0$ and small $\rho$. The units in $u$ matter for the
coefficient. Peres \cite[Theorem 3]{Peres} obtained infinity for
sufficiently small coefficients and vanishing for smaller denominator
powers for deterministic nonuniform carpets, in the corresponding
natural-log convention. See also \cite[p.~6]{Fraser}. We give the
coefficient calculation and the transfer to spatial fibers in detail.

\begin{theorem}\label{thm:unit}
In this setting $\HH^{\rho^pG_{\lambda_*}(\rho)}(K)=\infty$.
One probability on $K$ has absolutely continuous reading laws for all
admissible tuples, with almost every fiber under those laws of dimension
zero and infinite $\HH^{G_{\lambda_*}}$-measure. For $\lambda>\lambda_*$
the corresponding source measure vanishes and volume-almost every
fiber of each Lipschitz output has zero $\HH^{G_\lambda}$-measure.
The ordinary population is carried by a set of dimension strictly below
$p$.
\end{theorem}

\subsection{An entropy bound for arbitrary covers}

Consider the deterministic fast carpet and its nested cells specifying
$n$ columns and $\elln$ rows. If its $\rho G_\lambda(\rho)$ Hausdorff
measure is positive, there is a probability on addresses assigning
each such cell mass at most $K_4 C^{-n}G_\lambda(C^{-n})$.
Indeed give each node this capacity without $K_4$, taking positive
capacities also at the finitely many initial levels. A sequence of
finite cuts of total capacity tending to zero would have minimum depths
tending to infinity and cover the carpet at vanishing cost, since the
gauge is doubling. In each finite truncation a flow to the bottom can
achieve the least cut capacity, by recursively taking the lesser of
a node's capacity and the sum of the values at its children. A diagonal
limit and normalization at the root give the probability.

Let $p_n$ be the average of its row marginals through $n$ and
$z_n=p_n\cdot e-\bar e$. Put $l=\elln$. Entropy of the cell partition
is at least the negative log maximum cell mass and at most the sum of
the row entropies plus expected log column counts. Concavity and
$H(p_l)=\log B-p_l\cdot e/r-D(p_l\Vert q)$ give
\begin{align*}
 n\log C+\lambda n/(\log n)^2-O(1)
 &\le l H(p_l)+n p_n\cdot e\\
 &=n\log C+n(z_n-z_l)-lD(p_l\Vert q)+O(1).
\end{align*}
Set $\ell_0=\log r$, $b_*=r/(2V_e)$. Along
$n_{i+1}=\ell(n_i)$, $\log n_i=i\ell_0+O(1)$.
The bounded sequence $x_i=z_{n_i}$ eventually decreases, and the
differences tend to zero, forcing $D(p_{n_{i+1}}\Vert q)\to0$.
Thus $x_i$ decreases to zero. For $z=p\cdot e-\bar e$,
\[
 D(p\Vert q)\ge sz-\log\E_q\exp(s(e-\bar e))
               \ge z^2/(2V_e)-O(|z|^3),\qquad s=z/V_e .
\]
If $\lambda>\lambda_*=\ell_0^2/(4b_*)$, choose
$0<c<\lambda/\ell_0^2$ and $0<b'<b_*$ with $4cb'>1$.
For all large $i$ the entropy inequality gives
\[
                    x_i-x_{i+1}\ge c/i^2+b'x_{i+1}^2 .
\]
Reciprocals increase by at least $b'/(1+b'x_{i+1})$, so
$L_*=\liminf i x_i$ is finite. Summing the inequality to infinity,
using $x_j\ge (L_*-\epsilon)_+/j$ eventually, gives
$L_*\ge c+b'L_*^2$, which is impossible. The deterministic fast
measure is therefore zero for this gauge. Filling the slow cube at
each covering diameter multiplies the ball count by $O(\rho^{-m})$,
giving the asserted source upper bound. Slicing proves the fiber
upper bound. A countable choice of $\lambda\downarrow\lambda_*$ suffices.

\subsection{A third-order gain at the coefficient}

Let $q(z)$ be the exponential tilt of $q$ by $e$ with mean
$\bar e+z$. It exists smoothly for small $z$ since the derivative of
the mean in the tilt parameter at zero is $V_e$. The relative entropy
is the Legendre transform of the centered log moment generating function.
Its Taylor expansion is
\[
       I(z)=D(q(z)\Vert q)=z^2/(2V_e)+d_3z^3+O(z^4).
\]
It is convenient to prescribe the cumulative mean shift.
For all large $n$ put
\[
 T(n)=n\left(\frac{c}{\log n}+\frac{d}{(\log n)^2}\right),
 \qquad c=\frac{\ell_0}{2b_*}.
\]
Use independent rows with laws $q(z_i')$, $z_i'=T(i)-T(i-1)$
for sufficiently large $i$, and $z_i'=0$ before that. Choose $d$
first and then the starting index. Use independent uniform column
choices within each row.

Write $\bar z_n'=n^{-1}\sum_{i\le n}z_i'$. For $L_0=\log n$,
\[
 \bar z_n'=c/L_0+d/L_0^2+O(1/n),\qquad
 n^{-1}\sum_{i\le n}I(z_i')=I(\bar z_n')+O(L_0^{-4}).
\]
For the second estimate, the first $\sqrt n$ terms are bounded.
For $\sqrt n\le i\le n$ the mean value theorem bounds
$|z_i'-\bar z_n'|$ by $O((1+\log(n/i))/L_0^2)$. Its mean square
is $O(L_0^{-4})$ by integration. Expand $I$ about the average and
cancel the linear term.

The mean information of the cell at $n$, minus $n\log C$ and divided
by $n$, is
\[
 \bar z_n'-\bar z_l'-r I(\bar z_l')+O(L_0^{-4}),\qquad l=\elln ,
\]
by the row entropy identity above. Since $\log l=L_0+\ell_0+O(1/n)$,
this is
\begin{align*}
 &\frac{\ell_0 c-b_*c^2}{L_0^2}
 +\frac{2\ell_0 d-\ell_0^2c-2b_*c(d-\ell_0 c)-r d_3c^3}{L_0^3}
 +O(L_0^{-4})\\
 &\hspace{12mm}=\frac{\lambda_*}{L_0^2}
       +\frac{\ell_0 d-r d_3 c^3}{L_0^3}+O(L_0^{-4}) .
\end{align*}
Take $d$ large enough to make the third-order coefficient positive.
The cell information is a sum of independent uniformly bounded terms,
grouping the row and column at each position. Hoeffding gives failure
probability $O(\exp(-c' n/L_0^6))$ for a deviation by a sufficiently
small fixed multiple of $n/L_0^3$. Restrict to a positive-probability
set on which the lower bound holds for all $n$ past a common starting
point and normalize. The resulting fast law $\nu$ satisfies, by bounded
overlap, for any fixed radius multiplier $K_5$,
\begin{equation}\label{sharpball}
 \sup_v\nu(B(v,K_5 C^{-n}))\lesssim C^{-n}\e^{-F_*(n)},\qquad
 F_*(n)=\frac{\lambda_* n}{(\log n)^2}+\frac{\eta n}{(\log n)^3}
\end{equation}
for some $\eta>0$.

\subsection{Transfer without losing the coefficient}

Take $u_j=\exp(F_*(j)-\eta j/(2(\log j)^3))$ for all large $j$,
with bounded positive initial choices. By \eqref{sharpball}, the
contribution of annulus $j$ to the potential is
$O((j+1)\exp(-\eta j/(2(\log j)^3)))$. Its tail from $j$ onward is
$O(\exp(-c j^{3/4}))$, giving \eqref{global}. Here $W_n=0$ for
every prefix. A fast prefix of length $n$ lies in a ball of radius
$O(B^{-n})$. Set $j_0=\lfloor n/r\rfloor$. For distances at most
$C^{-j_0}$ use the global tail. At larger distances the integrand is
at most $O((j_0+1)C^{j_0}u_{j_0})$ by the annular bound, and the whole
prefix mass is $O(C^{-j_0}\e^{-F_*(j_0)})$. This proves \eqref{prefix}
with the same decay power. Also $a^nR_n=M^n\nu[u]\lesssim(M/B)^n$,
so \eqref{lik} holds.

At radius $\rho$ one autocorrelation at index
$\lfloor\log_C(1/\rho)\rfloor-O(1)$ bounds the kernel from below by
a multiple of that weight throughout the ball. Its product with
$G_{\lambda_*}(\rho)$ tends to infinity by the unused third-order
margin. Proposition~\ref{prop:transfer}, a successful restart and
the bounded-potential argument prove the asserted fiber infinity.
Slicing would force finite fiber measure at volume-almost every
reading if the source measure were finite. The absolutely continuous
nonzero reading law rules this out. Finally the ordinary row law
$p_y'=N_y/|S|$ differs from $q$, and
\[
             rH(p')+p'\cdot e=\log C-rD(p'\Vert q)<\log C .
\]
Equation \eqref{typcount} gives the strictly smaller population carrier
dimension. This proves Theorem~\ref{thm:unit}.

\section{Examples and distinctions}\label{sec:examples}

\subsection{Uniform rows and eight children}

Let $P$ be uniform on $R_0$ rows with exactly $N$ columns in each.
Put $d_y=\log_B R_0$, $e_z=\log_C N$ and
\[
                   T=aR_0 C^{1-d_y}.
\]
Assume $d_y+e_z>1$. Both constraints are maximized at $P$, by maximal
row and conditional entropy and nonnegativity of relative entropy.
Thus
\[
        d(P)=\beta=\min\{d_y+e_z-1,\ \log_C(M/T)\}.
\]
For independent draws, every admissible image has positive volume
exactly when $M>T$. For general lists the same statement
holds when $0<d_y<1$. At $d_y=1$ use the group test of
Theorem~\ref{thm:crit} for equality.

In the positive-volume cases both box dimensions of the whole fiber at
almost every population reading are also $\beta$. At the allowed
equality $M=T$, $d_y=1$, this follows from Corollary~\ref{cor:boundary}
since $P=Q$ and the observed fibers are finite. For $M>T$ at every level
the full deterministic cells give $O(C^{n(m+d_y+e_z)})$ balls, while
filling the prefixes at the $Z_n=O(M^n)$ vertices gives
$O(M^n C^{mn}a^{-n} R_0^{\elln-n})$ balls. The smaller bound is
$O(C^{n(p+\beta)})$. Integrate the section counts as for \eqref{typcount}
to bound upper box dimension, then use Theorem~\ref{thm:sample} for
the Hausdorff lower bound.

For one slow axis in base $2$ and two binary digit sets in bases $3,6$,
\[
 T=4\cdot 6^{1-\log_3 2}=7.7491214\ldots .
\]
For instance, $7<T<8$ follows from
$0.6931<\log2<0.6932$, $1.0986<\log3<1.0987$ and
$\log(7/4)<0.56$. These bounds follow by summing
$2\sum_{j\ge0}x^{2j+1}/(2j+1)$ at $x=(u-1)/(u+1)$ for $\log u$
through $j=10$ and bounding the remaining terms by a geometric series.
The fair independent bits with eight children have $M=a|S|=8$.
This is above the volume threshold, although the matching process for
any prescribed full word has mean one at every step. The whole fiber
and the exact dimensional conditional have the exponent stated in
Section~\ref{sec:results}. In particular almost every observed sphere
intersection contains uncountably many points of $K$ on a circle.
Every nonempty relatively open part of $K$ gives positive area as well,
since it contains the image of a ray cylinder of positive mass.
Seven children give $\beta<0$. If $z=y$ digit by digit, then the
conditional column entropy is zero and $J(Q)\le r\log 2-\log6<0$
for all $Q$.

\subsection{Changing a coupling while preserving all three marginals}

Keep eight children. At each independent draw take two independent fair
bits $X,Y$ and a further independent bit $E$ with
$\Prob(E=1)=\delta\in(0,1/2]$. Write $(X,Y,Y+E\bmod 2)$.
For each coordinate the entire one-coordinate labelled tree has the
same law for all $\delta$. The following computations apply also to
general lists with these mean counts, without that tree-law assertion.

Let $h_2(x)=-x\log x-(1-x)\log(1-x)$ and
$K_0=(1-\log_3 2)\log6$. At a fixed mismatch frequency $x$,
$H(Y)\le\log2$ and $H(Z\mid Y)=H(E\mid Y)\le h_2(x)$.
Both are maximized by fair rows independent of the mismatch, and
$\lambda$ depends only on $x$. For these competitors
\begin{align*}
 J&=h_2(x)-K_0,\\
 L&=\log2-K_0-D(\operatorname{Bern}(x)\Vert\operatorname{Bern}(\delta)).
\end{align*}
For $\delta<1/2$ the two agree at
\[
        x_0(\delta)=\frac{\log(2(1-\delta))}
                            {\log((1-\delta)/\delta)} .
\]
This is the point where the cross entropy at $\delta$ equals $\log2$.
It lies strictly between $\delta$ and $1/2$ by evaluating that affine
function at the endpoints. To the left the smaller constraint is $J$
and is increasing. To the right it is $L$ and is decreasing.
Set $x_0(1/2)=1/2$. Thus
\[
         \beta=\frac{h_2(x_0(\delta))-K_0}{\log6},\qquad
         d(P)=\frac{h_2(\delta)-K_0}{\log6}.
\]
The function $x_0$ increases continuously from $0$ to $1/2$ by
implicit differentiation of the cross entropy, whose $\delta$ derivative
is $(\delta-x_0)/(\delta(1-\delta))<0$.
Define $x_*\in(0,1/2)$ and $\delta_c$ by
\[
 h_2(x_*)=K_0,\qquad x_0(\delta_c)=x_*,
 \qquad x_*=0.37445676\ldots,\quad \delta_c=0.25937670\ldots .
\]
At $\delta_c$ the optimizing rows are uniform and
$t=\log((1-x_*)/x_*)/\log((1-\delta_c)/\delta_c)\in(0,1)$.
Theorem~\ref{thm:crit} gives $\HH^2(K)=0$. Thus positive area holds
precisely for $\delta>\delta_c$. The ordinary population is singular
after observation throughout $\delta_c<\delta\le x_*$, including the
upper boundary by Theorem~\ref{thm:sample}. Above $x_*$ it has a density.
At $\delta=0.40$, $x_0=\log(1.2)/\log(1.5)$ and the dimensions at almost
every population reading are
\[
 \begin{array}{lr}
 \text{conditional population} &0.00654471\ldots\\
 \text{whole spatial fiber} &0.01494916\ldots .
 \end{array}
\]
The difference concerns the same readings.

\subsection{A mixed family with the exact cutoff}

Take $A_1=2,B=8,C=64$ and five rows of sizes $1,1,1,1,22$.
Let $q_y\propto N_y^b$ where $0<b<1/2$ solves
\[
                         2H(q)+q_5\log22=\log64 .
\]
The left side starts at $2\log5+\tfrac15\log22<\log64$
and reaches $2\log(4+\sqrt{22})>\log64$ at $1/2$. Its derivative is
$(1-2b)\Var_q(\log N_y)$, so the root exists and is unique in that
interval. Write $D=1/b>2$. For any $A\in(1,2)$ define
\begin{gather*}
 k=A-D,\qquad t=\frac{D-2}{D-A},\quad
 w_y=k(\log q_y+H(q)),\\
 Z_0=\sum_y N_y\e^{w_y},\quad
 P(y,z)=\e^{w_y}/Z_0,\qquad M=2 Z_0 .
\end{gather*}
Since $\sum q_y w_y=0$, at least one $w_y\ge0$ and $M>1$.
Mixing adjacent integer list lengths realizes this mean, with independent
labels if desired. Because $N_y\propto q_y^D$ and $D+tk=2$, the
optimizer in \eqref{pressure} at $t$ has exactly those rows and uniform
columns within them. Its $J$ and $\lambda$ both vanish. Thus $f(t)=0$
is the minimum. The two coefficients are $2-tk=D$ and
$2+(1-t)k=A$. The support and the optimizer stay fixed throughout.
\begin{center}
\begin{tabular}{@{}c r l@{}}
\toprule
$A$ & $M$ (approximately) & Conclusion\\
\midrule
$6/5$ & $27.020248$ & $\HH^2(K)=0$\\
$\sqrt[3]{2}$ & $27.063558$ & $\HH^2(K)=0$\\
$33/25$ & $27.118727$ & Positive area for every admissible pair\\
\bottomrule
\end{tabular}
\end{center}
The middle verdict uses the exact identity for the coefficient.
The means in the table are for orientation only.

\subsection{Positive area at dimension two and a list comparison}

In bases $2,4,16$ allow $(0,0)$ and $(1,j)$ for $0\le j\le8$
as the fast pairs. Draw twenty independent uniform full labels with
replacement at each vertex. Here $1+\sqrt9=4$, $q=(1/4,3/4)$ and
\[
      \lambda_*=\tfrac3{16}(\log3\,\log2)^2=0.10872792\ldots .
\]
Theorem~\ref{thm:unit} gives a two-dimensional source and positive
area for every admissible pair. The ordinary row frequencies are
$(1/10,9/10)$ and the population carrier dimension is at most
$1+(2h_2(0.9)+0.9\log9)/\log16=1.94773092\ldots$.

Finally, in bases $2,3,9$ take all three rows, two columns per row,
and $M=6$. Choose one of the two columns uniformly for each $(\xi,y)$
group, or take six independent uniform labels with replacement. Both
have mean $1/2$ per label and $t=1$, $d_y=1$, $M=T$. In the first
model the full base lifts to a graph and all admissible images have
positive area. In the second the fluctuating group counts give
$\HH^2(K)=0$. Mean counts alone cannot settle this boundary.

\section*{AI disclosure}
{\small This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. Astra 6.3 and generative AI assisted with mathematical
derivations, literature analysis, critique, and manuscript preparation. The
results are presented with written proofs. No human proof verification or
formalization is claimed.\par}


\begin{thebibliography}{99}
\small
\bibitem{AS}
P. Allaart and L. Streck.
\emph{The dimension of random subsets of self-similar sets generated
by branching random walk}. \arx{2506.22959v2}.

\bibitem{BF}
J. Barral and D.-J. Feng.
\emph{Dimensions of random statistically self-affine Sierpinski sponges
in $\R^k$}. \arx{2002.00642}.

\bibitem{BGS}
I. Benjamini, O. Gurel-Gurevich and B. Solomyak.
\emph{Branching random walk with exponentially decreasing steps, and
stochastically self-similar measures}. \arx{math/0608271}.

\bibitem{BOP}
T. Borges, Y. Ou and M. Pasquariello.
\emph{From weighted paraboloid restriction to $k$-stars and distance
graphs}. \arx{2607.10574v1}.

\bibitem{FJ}
K. Falconer and X. Jin.
\emph{Dimension conservation for self-similar sets and fractal
percolation}. \arx{1409.1882}.

\bibitem{Fraser}
J. M. Fraser.
\emph{Fractal geometry of Bedford--McMullen carpets}. \arx{2008.10555}.

\bibitem{GPPP}
A. Greenleaf, E. A. Palsson, M.-Q. Pham and G. Psaromiligkos.
\emph{Pinned configuration sets and slicing theorems via Fourier
integral operators}. \arx{2610.32088v2}.

\bibitem{HJJL}
R. Hovila, E. J\"arvenp\"a\"a, M. J\"arvenp\"a\"a and F. Ledrappier.
\emph{Besicovitch--Federer projection theorem and geodesic flows on
Riemann surfaces}. \arx{1104.3453}.

\bibitem{Jaffuel}
B. Jaffuel.
\emph{The critical barrier for the survival of the branching random
walk with absorption}. \arx{0911.2227}.

\bibitem{NPS}
F. Nazarov, Y. Peres and P. Shmerkin.
\emph{Convolutions of Cantor measures without resonance}. \arx{0905.3850}.

\bibitem{Peres}
Y. Peres.
\emph{The self-affine carpets of McMullen and Bedford have infinite
Hausdorff measure}. Math. Proc. Cambridge Philos. Soc. \textbf{116}
(1994), 513--526.
\href{https://doi.org/10.1017/S0305004100072789}{doi:10.1017/S0305004100072789}.

\bibitem{PR}
Y. Peres and M. Rams.
\emph{Projections of the natural measure for percolation fractals}.
\arx{1406.3736}.

\bibitem{RS}
M. Rams and K. Simon.
\emph{Projections of fractal percolations}. \arx{1306.3844}.

\bibitem{SS}
P. Shmerkin and V. Suomala.
\emph{Spatially independent martingales, intersections, and applications}.
\arx{1409.6707}.
\end{thebibliography}
\end{document}